\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath,amsthm,mathtools,booktabs,xcolor}
\usepackage[margin=1.15in]{geometry}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,
  pdftitle={An explicit determinantal formula for limits of iterative proportional fitting with a binary variable},
  pdfauthor={Shankar Sivarajan}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{computation}[theorem]{Computation}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\stirling}[2]{\genfrac\{\}{0pt}{}{#1}{#2}}

\title[Limits of iterative proportional fitting with a binary variable]{An explicit determinantal formula for limits of iterative proportional fitting with a binary variable}
\author{Shankar Sivarajan}
\makeatletter
\g@addto@macro\@setauthors{%
  \begin{center}\footnotesize
  Department of Computational Medicine and Bioinformatics\\
  University of Michigan, Ann Arbor, MI, USA\\
  \href{mailto:sivarajn@umich.edu}{\texttt{sivarajn@umich.edu}}
  \end{center}}
\makeatother

\begin{document}

\begin{abstract}
Iterative proportional fitting rescales a table cyclically to match prescribed margins. For a three-way table and its three two-way margins, the limit is in general an algebraic function of degree greater than one, and from the uniform seed it is the maximum likelihood estimate under the no-three-way-interaction model. When one variable is binary, this model describes logistic regression of a binary response on two categorical factors without interaction, and for $2\times2\times K$ tables, the model of homogeneous association with a common odds ratio. In the $2\times2\times K$ case, the limit is determined by a root of an explicit $2^K\times2^K$ determinant built from one $2\times2$ companion pencil per stratum, whose roots we classify; for the uniform seed, the estimate is a root of a polynomial of degree $2^K-1$, giving an elementary proof of the maximum likelihood degree. For $2\times J\times K$ tables, the fitting equations form a multiparameter eigenvalue problem yielding a pencil of size $J^{K-1}K^{J-1}$ whose eigenvalues are the values of one cell at all complex solutions; the remaining joint eigenvalues are semisimple and correspond to smaller saturated subproblems. For the uniform seed this pencil degenerates; along a generic line of seeds, the complex solutions converge to solutions whose poles form disjoint bicliques, each the limit of a number of solutions given by Tutte polynomial values $\mathcal T(0,1)$. We count the solutions with poles as signed Euler characteristics, determining the limiting eliminant. Finally, every complex solution is a fixed point of the iteration; we characterize linear attraction at real solutions and prove that when one variable is binary the fitted table is the only such solution, conjecturing this for tables of every format.
\end{abstract}

\maketitle

\section{Introduction}

Iterative proportional fitting adjusts a table to prescribed margins by rescaling it cyclically to match each margin in turn. It was introduced by Deming and Stephan~\cite{DemingStephan}, its convergence was proved in general by Csisz\'ar~\cite{Csiszar}, and it is used wherever a table must be reconciled with known totals, from sample-survey adjustment to the analysis of contingency tables~\cite{Agresti,BFH}. For a three-way table and its three two-way margins, started from a positive seed table $T=(t_{ijk})$, the limit is the unique positive table of the form $P_{ijk}=t_{ijk}a_{ij}b_{ik}c_{jk}$ with the given margins; for the uniform seed $T=\one$ it is the maximum likelihood estimate under the no-three-way-interaction model~\cite{Birch}. Unlike the estimate under the independence model, which is a product of margins, this limit is in general an algebraic function of the data of degree greater than one, and it is computed by the iteration itself. Our aim is to describe it exactly: we show that, when one variable is binary, a coordinate of the limit is a root of an explicit determinant, and we identify the remaining roots as the corresponding coordinates of the other complex solutions of the fitting equations. The determinants are a structural description of the limit, not a faster algorithm for computing it.

Suppose that one of the three variables is binary. The no-three-way-interaction model for a $2\times J\times K$ table is equivalent to the logistic regression of a binary response on two categorical factors without interaction. For $J=2$, it is the model of homogeneous association for $K$ stratified $2\times2$ tables, as in stratified case--control studies~\cite{MantelHaenszel}, under which the odds ratio is the same in every stratum; the margins $n_{ij+}$, $n_{i+k}$, and $n_{+jk}$ are sufficient, and the common odds ratio $\hat\psi$ of the fitted table is its unconditional maximum likelihood estimate, as distinct from the conditional estimate obtained by conditioning on the stratum margins. For $K=2$, Bartlett~\cite{Bartlett} reduced the fit to a cubic equation (see also~\cite{Teuscher}). Norton~\cite{Norton} gave a scheme of successive approximation for $2\times2\times K$ tables and their generalizations, Roy and Kastenbaum~\cite{RoyKastenbaum} wrote the likelihood equations of an $r\times s\times t$ table as $(r-1)(s-1)(t-1)$ simultaneous equations and solved them numerically, and Birch~\cite{Birch} proved that the likelihood equations have a unique positive solution, at which the likelihood is maximized. For general $K$, the estimate is characterized by the equality of the observed and fitted totals of the cell $(1,1)$, $\sum_kn_{11k}=\sum_k\xi_k(\psi)$, where $\xi_k(\psi)$ is the root in the feasible range of a quadratic equation in stratum $k$, and $\hat\psi$ is computed iteratively~\cite{BreslowDay}. The Mantel--Haenszel estimator~\cite{MantelHaenszel} is explicit, but it is a different estimator. In algebraic terms, the $2\times J\times K$ model is the Lawrence lifting of the vertex-edge incidence matrix of the complete bipartite graph $K_{J,K}$, the design matrix of the independence model of a $J\times K$ table~\cite{BrysiewiczMaraj}.

We show that $\hat\psi$ is a root of an explicit polynomial, given as a single determinant of size $2^K$, and we identify all of its roots (Theorem~\ref{thm:main} and Corollary~\ref{thm:mle}). The determinant eliminates the stratum quadratics from the equation $\sum_k\xi_k(\psi)=n_{11+}$: each stratum contributes a quadratic in its own entry $P_{11k}$, with coefficients linear in $\psi$, and the coupling is a Kronecker sum of the companion pencils of these quadratics. For $T=\one$ and $n_{11+}\neq\sum_kn_{1+k}n_{+1k}/n_{++k}$, the determinant is $(\psi-1)^{K2^{K-1}-2^K+1}F(\psi)$, where $F$ has degree $2^K-1$; its roots are the common odds ratios of all complex critical points of the likelihood, and for generic margins they are simple. The number of complex critical points of the likelihood for generic data is the maximum likelihood degree of the model; the value $2^K-1$ was conjectured in~\cite{AmendolaEtAl} and proved in~\cite{BrysiewiczMaraj}, and our argument gives an elementary proof of it together with an explicit polynomial. The estimate $\hat\psi$ is the unique root that belongs to a positive solution (Proposition~\ref{prop:select}). For every positive seed the determinant has degree $K2^{K-1}$; up to a factor depending only on the seed, its leading and constant coefficients are products of linear forms in the margins, and for generic margins its zeros at the inverses of the stratum odds ratios of the seed have explicit orders, while its other roots are the parameters of the complex solutions (simple for generic margins).

For $2\times J\times K$ tables we write the fitted odds as $s_{jk}\alpha_j\beta_k$, where $s_{jk}=t_{1jk}/t_{2jk}$ are the odds of the seed. Each column margin is then a secular equation, one whose terms are rational functions with simple poles, and after inverting the row parameters each margin equation becomes the singularity condition for a matrix depending linearly on $(1/\alpha_1,\dots,1/\alpha_J,\beta_1,\dots,\beta_K)$: the fit is a multiparameter eigenvalue problem in the sense of Atkinson~\cite{Atkinson}. Eliminating the column parameters leaves $J-1$ row parameters, up to scaling; for $J=2$ a single one remains, which is why Section~\ref{sec:22K} obtains an explicit determinant. We prove that for a generic seed table and generic margins the commuting operators of this problem, restricted to an explicit invariant subspace, give a matrix pencil of size $J^{K-1}K^{J-1}$ whose eigenvalues are exactly the values of the cell $(1,1,1)$ at all complex solutions (Theorem~\ref{thm:corner}). The remaining joint eigenvalues of the operators are the complex solutions of smaller problems of the same kind, in which some rows of the fitted table are saturated and some columns are dropped; we count them and show that they are semisimple, with explicit multiplicities (Theorem~\ref{thm:boundary}).

For the uniform seed the pencil is in general singular, and we follow the eliminants along a generic line of seeds $T=\one+\eta T'$. As $\eta\to0$ the parameters of the complex solutions converge; the limits are solutions whose poles form disjoint bicliques, that is, complete bipartite subgraphs of the complete bipartite graph on rows and columns, and each is the limit of a number of solutions given by a product of values $\mathcal T(0,1)$ of the Tutte polynomials of its bicliques, values that count the critical points of master functions on generic translates of graphic hyperplane arrangements~\cite{OrlikTerao}. This determines the limit of the eliminants, of which the maximum likelihood eliminant is a factor (Theorem~\ref{thm:limit}). The solutions with poles on given bicliques are the critical points of a master function on a very affine variety, so their number is its signed Euler characteristic~\cite{Huh}, which we compute; without poles this recovers the maximum likelihood degree (Proposition~\ref{prop:polecount}). As a consequence, $J^{K-1}K^{J-1}$ is a weighted count of solutions with poles, with explicit weights and numbers (Corollary~\ref{cor:count}).

For three-way tables of any format, every complex solution is a fixed point of iterative proportional fitting, although from a positive seed the iteration stays positive and reaches only $\hat P$. We compute the derivative of one cycle at each complex solution; at $\hat P$ its spectral radius is the local rate of convergence of the iteration. For a solution $S$ with real entries, the relevant quadratic form is $H_S(z)=\sum_{ijk}S_{ijk}z_{ijk}^2$, the quadratic form of the derivative of the margins with respect to the log-linear parameters, restricted to the tangent space of the model: the solution is linearly attracting if the form is positive definite and linearly unstable if the form is nondegenerate and not positive definite (Theorem~\ref{thm:realfix}), and for generic data one of the two holds. For $2\times J\times K$ tables, the fitted table is the only solution with real entries that is linearly attracting (Theorem~\ref{thm:22Kreal}), and we conjecture that this holds for tables of every format (Conjecture~\ref{conj:attract}). Complex solutions other than $\hat P$ can be linearly attracting.

For matrix and tensor scaling with one-dimensional margins, each entry of the limit is a root of a multilinear resultant that is a single Sylvester determinant~\cite{Sivarajan}. For two-way margins, as here, each entry of the limit is a root of a sparse resultant on the toric variety of the model~\cite{Sivarajan}, for which general formulas are quotients of determinants of Macaulay type~\cite{DAndrea}; the constructions of the present paper use instead the slice structure of the model and the theory of multiparameter eigenvalue problems.

Code reproducing the numerical examples in Appendix~\ref{sec:examples} is available at \url{https://github.com/shankarsivarajan/ipf-binary-eliminant}.

\section{Setting}\label{sec:setting}

Let $n=(n_{ijk})$ be a positive $I\times J\times K$ table and $T=(t_{ijk})$ a positive seed table of the same format. The model $\mathcal M_T$ consists of the positive tables $P_{ijk}=t_{ijk}a_{ij}b_{ik}c_{jk}$. A table $P\in\mathcal M_T$ with $P_{ij+}=n_{ij+}$, $P_{i+k}=n_{i+k}$, and $P_{+jk}=n_{+jk}$ exists and is unique~\cite[Thms.~2.1, 3.1, Cor.~3.1]{Csiszar} (for $T=\one$ see also~\cite{Birch}), and iterative proportional fitting started at $T$ converges to it~\cite[Thm.~3.2]{Csiszar}; we call it the fitted table $\hat P$. For $T=\one$ it is the maximum likelihood estimate under the no-three-way-interaction model. A \emph{complex solution} is a table $P=T\circ(a_{ij}b_{ik}c_{jk})$ with complex factors and nonzero entries that has the margins of $n$. The fitted table is the unique positive complex solution, and for $T=\one$ the complex solutions are the critical points with nonzero entries of the log-likelihood on the model, so for generic data their number is the maximum likelihood degree of the model. By the \emph{eliminant} of a cell we mean a polynomial whose roots are its values at the complex solutions.

Let $\mathbf A$ be the design matrix of the model, whose rows are the indicator functions of the cells of the three margins. Near a complex solution $S$, the tables $S\circ\exp(\mathbf A^\top\vartheta)$ with log-linear parameters $\vartheta$ form the model, and the derivative at $\vartheta=0$ of their margins is $\mathbf A\diag(S)\mathbf A^\top$. We call $S$ \emph{nondegenerate} if this derivative, as a map from $\vartheta$ modulo $\ker\mathbf A^\top$ to the column space of $\mathbf A$, is invertible.

A property holds for \emph{generic} data if it holds outside a proper Zariski-closed set, that is, for all data outside the zero set of some nonzero polynomial in the entries of $n$ and $T$, or in the margins and $T$, as the context indicates; when $T$ is fixed, the polynomial is in the data that vary. In particular, it holds with probability one for data drawn from any distribution with a density with respect to Lebesgue measure. If a property holds for generic margins for every fixed $T$, it holds for generic $(T,n)$, since the set where it fails is constructible and meets every fiber in a proper closed subset.

\begin{lemma}\label{lem:nondeg}
Fix $T$. For generic margins, every complex solution is nondegenerate.
\end{lemma}

\begin{proof}
The model, with nonzero entries, is the orbit of $T$ under a torus acting through $\exp(\mathbf A^\top\vartheta)$, a nonsingular irreducible variety of dimension $\operatorname{rank}\mathbf A$, and taking margins maps it to the column space of $\mathbf A$, of the same dimension. The map is dominant, since its image contains the margins of all positive tables, a Euclidean-open and hence Zariski-dense set. By generic smoothness~\cite[Cor.~III.10.7]{Hartshorne}, for generic margins every point of the fiber is a regular point, which is the claim.
\end{proof}

From now until Section~\ref{sec:ipf}, $I=2$. Write $m_{jk}=n_{+jk}$, $R_j=n_{1j+}$, $C_k=n_{1+k}$, $s_{jk}=t_{1jk}/t_{2jk}$, and $X_{jk}=P_{1jk}$. A table with cell totals $m$ lies in $\mathcal M_T$ exactly when its odds have the form
\begin{equation}\label{eq:odds}
\frac{X_{jk}}{m_{jk}-X_{jk}}=s_{jk}\,\alpha_j\beta_k,
\end{equation}
and then it has the prescribed margins exactly when
\begin{equation}\label{eq:margins}
\sum_kX_{jk}=R_j\quad(1\le j\le J),\qquad\sum_jX_{jk}=C_k\quad(1\le k\le K).
\end{equation}
The parameters $(\alpha,\beta)$ are determined up to $(\alpha,\beta)\mapsto(\lambda\alpha,\lambda^{-1}\beta)$, and one of the equations~\eqref{eq:margins} follows from the others since $\sum_jR_j=\sum_kC_k$. Thus a complex solution is a pair $(\alpha,\beta)\in(\C^*)^J\times(\C^*)^K$, modulo scaling, with $1+s_{jk}\alpha_j\beta_k\neq0$ for all $j,k$, such that $X_{jk}=m_{jk}s_{jk}\alpha_j\beta_k/(1+s_{jk}\alpha_j\beta_k)$ satisfies~\eqref{eq:margins}. In the coordinates $(m,\alpha,\beta)$ on the model, the margins are $m$ together with the sums in~\eqref{eq:margins}, so a complex solution is nondegenerate exactly when the Jacobian of $(\sum_kX_{jk})_{j<J}$ and $(\sum_jX_{jk})_k$ with respect to $(\alpha,\beta)$ modulo scaling is nonsingular. We use these definitions also for arbitrary complex data: odds $s_{jk}$ and nonzero numbers $m_{jk}$, $R_j$, $C_k$ with $\sum_jR_j=\sum_kC_k$, not necessarily coming from positive tables.

\section{The common odds ratio of a \texorpdfstring{$2\times2\times K$}{2x2xK} table}\label{sec:22K}

Let $J=2$. For each stratum $k$ write
\[
r_k=n_{1+k},\qquad r'_k=n_{2+k},\qquad c_k=n_{+1k},\qquad N_k=n_{++k},\qquad \rho_k=\frac{t_{11k}t_{22k}}{t_{12k}t_{21k}},
\]
and $N=n_{11+}$; thus $r_k=C_k$ and $c_k=m_{1k}$ in the notation of Section~\ref{sec:setting}. A table with the prescribed margins of stratum $k$ is determined by $x=P_{11k}$, with entries $x$, $r_k-x$, $c_k-x$, and $r'_k-c_k+x$. By~\eqref{eq:odds}, a positive table with the prescribed stratum margins lies in $\mathcal M_T$ exactly when its stratum odds ratios satisfy
\[
\frac{P_{11k}P_{22k}}{P_{12k}P_{21k}}=\psi\rho_k\qquad(1\le k\le K)
\]
for a common $\psi>0$, namely $\psi=\alpha_1/\alpha_2$; for $T=\one$ it is the common odds ratio. Clearing denominators, $x=P_{11k}$ is a root of
\begin{equation}\label{eq:quad}
q_k(x;\psi)=u_k(\psi)x^2+v_k(\psi)x+w_k(\psi),
\end{equation}
\[
u_k=1-\psi\rho_k,\qquad v_k=r'_k-c_k+\psi\rho_k(r_k+c_k),\qquad w_k=-\psi\rho_kr_kc_k,
\]
and the remaining margins $P_{ij+}$ hold exactly when $\sum_kP_{11k}=N$. Accordingly, a complex solution is a tuple $(\psi,x_1,\dots,x_K)$ with $\psi\neq0$, $q_k(x_k;\psi)=0$ and $x_k(r_k-x_k)(c_k-x_k)(r'_k-c_k+x_k)\neq0$ for every $k$, and $\sum_kx_k=N$. The nonvanishing condition on the entries is automatic.

\begin{lemma}\label{lem:nonzero}
If $\psi\neq0$ and $q_k(x;\psi)=0$, then the four entries $x$, $r_k-x$, $c_k-x$, and $r'_k-c_k+x$ are nonzero.
\end{lemma}

\begin{proof}
At the four values of $x$ where an entry vanishes, $q_k(0)=-\psi\rho_kr_kc_k$, $q_k(r_k)=r_kn_{+2k}$, $q_k(c_k)=r'_kc_k$, and $q_k(c_k-r'_k)=-\psi\rho_kr'_kn_{+2k}$, all nonzero.
\end{proof}

The quadratic~\eqref{eq:quad} is $\det(A_k-xB_k)$ for
\[
A_k=\begin{pmatrix}0&-w_k\\1&-v_k\end{pmatrix},\qquad B_k=\begin{pmatrix}1&0\\0&u_k\end{pmatrix}.
\]
For a $2\times2$ matrix $Y$ and $1\le k\le K$, write $Y^{(k)}=B_1\otimes\dots\otimes B_{k-1}\otimes Y\otimes B_{k+1}\otimes\dots\otimes B_K$, a $2^K\times2^K$ matrix. For $\psi$ with $u_k(\psi)\neq0$ let $x_k^\pm(\psi)$ be the two roots of $q_k(\,\cdot\,;\psi)$, and for $\varepsilon\in\{+,-\}^K$ let $\Sigma^\varepsilon(\psi)=\sum_kx_k^{\varepsilon_k}(\psi)$ be the branch sums, which are branches of an algebraic function of $\psi$.

Let $\rho$ be one of the values $\rho_k$ and $\mathcal G=\{k:\rho_k=\rho\}$. At $\psi=1/\rho$ the quadratics $q_k$, $k\in\mathcal G$, drop in degree: $v_k(1/\rho)=r_k+r'_k=N_k$, so near $1/\rho$
\begin{equation}\label{eq:pole}
x_k^-\to\frac{r_kc_k}{N_k},\qquad x_k^+=-\frac{N_k}{1-\psi\rho}+O(1)\qquad(k\in\mathcal G).
\end{equation}

\begin{lemma}\label{lem:generic}
Fix $T$. For generic margins:
\begin{enumerate}
\item no complex solution has parameter $1/\rho_k$ for any $k$;
\item every $\psi_0$ with $u_1(\psi_0)\cdots u_K(\psi_0)\neq0$ and $N=\Sigma^\varepsilon(\psi_0)$ for some branch $\varepsilon$ is not a branch point of any $x_k^\pm$, lies on exactly one branch, and is a simple zero of $N-\Sigma^\varepsilon$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix the stratum margins $r_k,r'_k,c_k$ and vary $N$. (1) By~\eqref{eq:pole}, at $\psi=1/\rho$ the finite branch sums take finitely many values, independent of $N$, and a complex solution with parameter $1/\rho$ requires $N$ to be one of them. (2) Suppose that the $2^K$ numbers $\sum_k(r_k\text{ or }c_k)$ are distinct. The branch points of the $x_k^\pm$ form a finite set $\Psi_0$, independent of $N$, and the finite values of the branch sums at the points of $\Psi_0$ form a finite set. Each branch sum is nonconstant: it tends to $\sum_k(0\text{ or }c_k-r'_k)$ as $\psi\to0$ and to $\sum_k(r_k\text{ or }c_k)$ as $\psi\to\infty$, and $c_k-r'_k=n_{11k}-n_{22k}<\min(r_k,c_k)$ and $0<\min(r_k,c_k)$, so the second limit exceeds the first. Hence each branch sum has finitely many critical values. Moreover, regard $N$ as an indeterminate. The product $\prod_ku_k^{2^{K-1}}\prod_\varepsilon(N-\Sigma^\varepsilon)$ is symmetric in the roots of each $q_k$, hence a polynomial in $\psi$ and $N$, whose roots in $N$ are the branch sums. Its discriminant with respect to $N$ is a polynomial in $\psi$ that does not vanish identically, because as $\psi\to\infty$ the $2^K$ roots in $N$ tend to the distinct limits $\sum_k(r_k\text{ or }c_k)$. Thus two distinct branches agree at only finitely many points $\psi\notin\Psi_0$. Excluding the resulting finitely many values of $N$ proves~(2) for these stratum margins. The set of margins at which (1) or (2) fails is constructible, being the projection of an algebraic set, and we have shown that its fiber over each choice of stratum margins of positive tables with distinct sums $\sum_k(r_k\text{ or }c_k)$ is finite. Since those stratum margins form a nonempty Euclidean-open (hence Zariski-dense) subset and $N$ varies independently of them, the set is contained in a proper Zariski-closed set of margins.
\end{proof}

\begin{theorem}\label{thm:main}
Define
\[
E(\psi)=\det\Bigl(N\,B_1\otimes\dots\otimes B_K-\sum_{k=1}^KA_k^{(k)}\Bigr).
\]
\begin{enumerate}
\item $E$ is a polynomial in $\psi$, and at every $\psi$ with $u_1(\psi)\cdots u_K(\psi)\neq0$,
\[
E(\psi)=\prod_{k=1}^Ku_k(\psi)^{2^{K-1}}\prod_{\varepsilon\in\{+,-\}^K}\bigl(N-\Sigma^\varepsilon(\psi)\bigr).
\]
\item The coefficient of $\psi^{K2^{K-1}}$ in $E$ is
\[
\prod_{k=1}^K(-\rho_k)^{2^{K-1}}\prod_{\mathcal A\subseteq\{1,\dots,K\}}\Bigl(N-\sum_{k\in\mathcal A}r_k-\sum_{k\notin\mathcal A}c_k\Bigr),
\]
and the constant term is $\prod_{\mathcal A}\bigl(N-\sum_{k\in\mathcal A}(c_k-r'_k)\bigr)$. Both are nonzero, so $\deg E=K2^{K-1}$ and $E(0)\neq0$.
\item If $u_1(\psi_0)\cdots u_K(\psi_0)\neq0$, then $E(\psi_0)=0$ if and only if $\psi_0$ is the parameter of a complex solution.
\item Let $\rho$ be one of the values $\rho_k$, attained by $g$ of them, and suppose that no complex solution has parameter $1/\rho$. Then $E$ has a zero of order exactly $e(g)=g\,2^{K-1}-(2^g-1)\,2^{K-g}$ at $1/\rho$.
\item Let $F=E/\prod_\rho(\psi-1/\rho)^{e(g_\rho)}$, the product over the distinct values $\rho$ of the $\rho_k$. For generic margins, $F$ is a polynomial of degree $K2^{K-1}-\sum_\rho e(g_\rho)$ with simple roots, and there is exactly one complex solution for each root, and no other complex solutions.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Where $u_k\neq0$ for all $k$, $B=B_1\otimes\dots\otimes B_K$ is invertible and
\[
N B-\sum_kA_k^{(k)}=B\Bigl(N-\sum_kI\otimes\dots\otimes B_k^{-1}A_k\otimes\dots\otimes I\Bigr).
\]
The eigenvalues of $B_k^{-1}A_k$ are the roots $x_k^\pm$ of $\det(A_k-xB_k)=q_k(x)$, the eigenvalues of a Kronecker sum are the sums of eigenvalues, one from each summand, and $\det B=\prod_ku_k^{2^{K-1}}$. The determinant is a polynomial in the entries, which are polynomials in $\psi$.

(2) As $\psi\to\infty$, $q_k/(\psi\rho_k)\to-(x-r_k)(x-c_k)$, so $\{x_k^+,x_k^-\}\to\{r_k,c_k\}$, while $u_k^{2^{K-1}}\sim(-\rho_k\psi)^{2^{K-1}}$. Hence $E(\psi)\psi^{-K2^{K-1}}$ tends to the stated product. At $\psi=0$, $u_k=1$ and $q_k=x(x+r'_k-c_k)$, with roots $0$ and $c_k-r'_k$. Since $r_k=n_{11k}+n_{12k}$, $c_k=n_{11k}+n_{21k}$, and $c_k-r'_k=n_{11k}-n_{22k}$, the factors are $-\sum_{k\in\mathcal A}n_{12k}-\sum_{k\notin\mathcal A}n_{21k}<0$ and $\sum_{k\notin\mathcal A}n_{11k}+\sum_{k\in\mathcal A}n_{22k}>0$.

(3) The factor $\prod u_k^{2^{K-1}}$ is nonzero and finite, so $E(\psi_0)=0$ exactly when there are roots $x_k$ of $q_k(\,\cdot\,;\psi_0)$ with $\sum_kx_k=N$. Since $E(0)\neq0$, $\psi_0\neq0$, and by Lemma~\ref{lem:nonzero} these roots give a complex solution.

(4) Let $\mathcal G=\{k:\rho_k=\rho\}$, so $u_k=1-\psi\rho$ for $k\in\mathcal G$, and the $u_k$ with $k\notin\mathcal G$ do not vanish at $1/\rho$. For a branch $\varepsilon$ let $\mathcal A=\{k\in\mathcal G:\varepsilon_k=+\}$. By~\eqref{eq:pole}, if $\mathcal A\neq\emptyset$, then $N-\Sigma^\varepsilon=(1-\psi\rho)^{-1}\sum_{k\in\mathcal A}N_k+O(1)$, which has valuation $-1$ in $\psi-1/\rho$ since $\sum_{k\in\mathcal A}N_k>0$; there are $(2^g-1)2^{K-g}$ such branches. The branches with $\mathcal A=\emptyset$ have finite limits at $1/\rho$, and a zero limit would give a complex solution with parameter $1/\rho$, by Lemma~\ref{lem:nonzero}. The prefactor $\prod_{k\in\mathcal G}u_k^{2^{K-1}}$ has a zero of order $g2^{K-1}$, which leaves a zero of order exactly $e(g)$.

(5) By Lemma~\ref{lem:generic}(1) and (4), $F$ is a polynomial with $F(1/\rho)\neq0$ for every $\rho$, of the stated degree by (2). Its roots are roots of $E$ at which all $u_k\neq0$, so by (3) each is the parameter of a complex solution, and by Lemma~\ref{lem:generic}(2) and the product in (1) it is a simple root and carries exactly one complex solution. Conversely, by Lemma~\ref{lem:generic}(1) every complex solution has a parameter at which all $u_k\neq0$, which by (3) is a root of $E$ other than the values $1/\rho$, that is, a root of $F$.
\end{proof}

For $g=1$, $e(1)=0$. In particular, if the $\rho_k$ are distinct, then $F=E$ and for generic margins there are exactly $K2^{K-1}$ complex solutions; this recovers the degree of the model~\cite[Cor.~8, Prop.~34]{AmendolaEtAl}. For $J=2$ the $\rho_k$ are distinct exactly when the odds $s_{jk}$ are cycle-generic in the sense of Section~\ref{sec:2JK}.

\begin{proposition}\label{prop:select}
Let $\underline x_k=\max(0,c_k-r'_k)$ and $\overline x_k=\min(r_k,c_k)$. For every $\psi>0$, each $q_k(\,\cdot\,;\psi)$ has exactly one root $\xi_k(\psi)$ in $(\underline x_k,\overline x_k)$, and $\xi_k$ is continuous and strictly increasing, with limits $\underline x_k$ and $\overline x_k$ as $\psi\to0$ and $\psi\to\infty$. There is exactly one $\hat\psi>0$ with $\sum_k\xi_k(\hat\psi)=N$; it is the parameter of the fitted table, $\hat P_{11k}=\xi_k(\hat\psi)$, and $E(\hat\psi)=0$.
\end{proposition}

\begin{proof}
On $(\underline x_k,\overline x_k)$ the four entries $x$, $r_k-x$, $c_k-x$, and $r'_k-c_k+x$ are positive, and
\[
\frac{d}{dx}\log\frac{x(r'_k-c_k+x)}{(r_k-x)(c_k-x)}=\frac1x+\frac1{r'_k-c_k+x}+\frac1{r_k-x}+\frac1{c_k-x}>0.
\]
The odds ratio increases from $0$ to $\infty$ on the interval, so it equals $\psi\rho_k$ at exactly one point $\xi_k(\psi)$, which depends continuously and increasingly on $\psi$. The sum $\sum_k\xi_k(\psi)$ therefore increases from $\sum_k\underline x_k$ to $\sum_k\overline x_k$. Since $n$ is positive, $n_{11k}\in(\underline x_k,\overline x_k)$, so $N\in(\sum\underline x_k,\sum\overline x_k)$ and $\hat\psi$ exists and is unique. The table with $P_{11k}=\xi_k(\hat\psi)$ is positive, has the prescribed margins, and has stratum odds ratios $\hat\psi\rho_k$, so it lies in $\mathcal M_T$ and equals $\hat P$. If all $u_k(\hat\psi)\neq0$, then $E(\hat\psi)=0$ by Theorem~\ref{thm:main}(3). Otherwise $\hat\psi=1/\rho$ for one of the values $\rho$, and in the proof of Theorem~\ref{thm:main}(4) the branch through the $\xi_k(\hat\psi)$ has a zero limit, so the order of $E$ at $1/\rho$ exceeds $e(g)\ge0$.
\end{proof}

\subsection*{The maximum likelihood case}

For $T=\one$ all $\rho_k$ equal $1$, so Theorem~\ref{thm:main}(4) applies with $g=K$.

\begin{corollary}\label{thm:mle}
Let $T=\one$ and suppose $N\neq\sum_kr_kc_k/N_k$. Then
\[
E(\psi)=(\psi-1)^{K2^{K-1}-2^K+1}F(\psi),\qquad\deg F=2^K-1,\qquad F(1)\neq0.
\]
No complex solution has parameter $1$, and the roots of $F$ are exactly the common odds ratios of the complex solutions; the maximum likelihood estimate $\hat\psi$ is the root of $F$ described in Proposition~\ref{prop:select}. For generic margins, $F$ has $2^K-1$ simple roots and there are exactly $2^K-1$ complex solutions, one for each root.
\end{corollary}

\begin{proof}
By~\eqref{eq:pole} with $\mathcal G=\{1,\dots,K\}$, the only branch with a finite limit at $\psi=1$ tends to $N-\sum_kr_kc_k/N_k\neq0$, so no complex solution has parameter $1$. Theorem~\ref{thm:main}(4) gives the order $e(K)=K2^{K-1}-2^K+1$, and (2) gives $\deg F$. The roots of $F$ are the roots of $E$ other than $1$, at which all $u_k=1-\psi$ are nonzero, so by Theorem~\ref{thm:main}(3) they are the common odds ratios of the complex solutions; the last statement is Theorem~\ref{thm:main}(5).
\end{proof}

The quantity $\sum_kr_kc_k/N_k$ is the expected value of $n_{11+}$ under conditional independence, which appears in the Mantel--Haenszel statistic~\cite{MantelHaenszel}; the hypothesis of Corollary~\ref{thm:mle} excludes exactly the case $\hat\psi=1$. The count $2^K-1$ is the maximum likelihood degree of the model; compare Proposition~\ref{prop:polecount}. The polynomial $F$ can have several real roots, each the common odds ratio of a solution with real entries (Example~\ref{ex:threereal}); among them $\hat\psi$ is singled out by positivity (Proposition~\ref{prop:select}).

\section{\texorpdfstring{$2\times J\times K$}{2xJxK} tables}\label{sec:2JK}

Return to general $J,K\ge2$, with the notation of Section~\ref{sec:setting}. Throughout this section the data are nonzero and satisfy $R_j\neq\sum_km_{jk}$ and $C_k\neq\sum_jm_{jk}$, as positive tables do (for them $R_j=n_{1j+}<n_{+j+}$ and $C_k<n_{++k}$) and generic data do. Set $\theta=(\alpha'_1,\dots,\alpha'_J,\beta_1,\dots,\beta_K)$ with $\alpha'_j=1/\alpha_j$, a point of $\PP^{J+K-1}$, and write $\omega_{jk}=s_{jk}\beta_k/\alpha'_j$, so that $X_{jk}=m_{jk}\omega_{jk}/(1+\omega_{jk})$. Let $\mathbf e_j$ denote the standard basis vectors, $\one$ the all-ones vector, and
\[
G_k=-I_J+\tfrac1{C_k}\,m_{\cdot k}\one^\top,\qquad G'_j=-I_K+\tfrac1{R_j}\,m_{j\cdot}\one^\top.
\]
Define the pencils
\begin{align*}
W_k(\theta)&=\beta_kG_k-\sum_{j=1}^J\frac{\alpha'_j}{s_{jk}}\mathbf e_j\mathbf e_j^\top\quad\text{on }\C^J\qquad(1\le k\le K),\\
V_j(\theta)&=\sum_{k=1}^K\beta_ks_{jk}\mathbf e_k\mathbf e_k^\top G'_j-\alpha'_jI_K\quad\text{on }\C^K\qquad(1\le j\le J-1).
\end{align*}
There are $J+K-1$ pencils in $J+K$ homogeneous parameters.

\begin{lemma}\label{lem:torus}
Let $\theta$ have all coordinates nonzero and $\alpha'_j+s_{jk}\beta_k\neq0$ for all $j,k$. Then all $W_k(\theta)$ and $V_j(\theta)$ are singular if and only if $(\alpha,\beta)$ is a complex solution. The kernels are then spanned by $X_{\cdot k}$ and $X_{j\cdot}$.
\end{lemma}

\begin{proof}
$W_k(\theta)x=0$ reads $x_j(\alpha'_j/s_{jk}+\beta_k)=\beta_km_{jk}(\one^\top x)/C_k$ for all $j$. A nonzero solution has $\one^\top x\neq0$, so up to scaling $x_j=m_{jk}\omega_{jk}/(1+\omega_{jk})$, and $\one^\top x=C_k$ holds exactly when $\sum_jX_{jk}=C_k$. The same computation for $V_j$ gives the row margins for $j<J$, and the row margin for $j=J$ follows from the others.
\end{proof}

Number the pencils $W_1,\dots,W_K,V_1,\dots,V_{J-1}$ as $Y_1,\dots,Y_{J+K-1}$, number the parameters $\theta_1,\dots,\theta_{J+K}$ in the order $\alpha'_1,\dots,\alpha'_J,\beta_1,\dots,\beta_K$, and write $Y_i(\theta)=\sum_q\theta_qA_{iq}$. Following Atkinson~\cite{Atkinson}, the operator determinant
\[
\Delta_p=(-1)^{p-1}\sum_{\pi}\operatorname{sgn}(\pi)\,A_{1\pi(1)}\otimes A_{2\pi(2)}\otimes\dots\otimes A_{J+K-1,\pi(J+K-1)}
\]
is the sum over the bijections $\pi$ from $\{1,\dots,J+K-1\}$ to $\{1,\dots,J+K\}\setminus\{p\}$, with the sign of $\pi$ as a permutation after the order-preserving identification of $\{1,\dots,J+K\}\setminus\{p\}$ with $\{1,\dots,J+K-1\}$. It acts on $\mathcal H=(\C^J)^{\otimes K}\otimes(\C^K)^{\otimes(J-1)}$, of dimension $J^KK^{J-1}$. We use two facts. First, $\Delta_p$ is singular if and only if there is a nonzero $\theta$ with $\theta_p=0$ at which all pencils are singular~\cite[Thm.~8.7.1]{Atkinson}. Second, if $\Delta_p$ is invertible, the operators $\Gamma_q=\Delta_p^{-1}\Delta_q$ commute, their joint eigenvalues are the points $\theta$, normalized by $\theta_p=1$, at which all pencils are singular, and the joint eigenspace at such a point is the tensor product of the kernels of the pencils~\cite[Thms.~6.7.2, 6.8.1, 6.9.1]{Atkinson}, \cite[Thm.~2]{Kosir}.

\begin{definition}
The ratios $s_{jk}$ are \emph{cycle-generic} if $s_{j_1k_1}s_{j_2k_1}^{-1}s_{j_2k_2}s_{j_3k_2}^{-1}\cdots s_{j_rk_r}s_{j_1k_r}^{-1}\neq1$ for every cycle $j_1,k_1,j_2,k_2,\dots,j_r,k_r$ in the complete bipartite graph on rows and columns. For a set $\sigma$ of rows and a set $\mathcal B$ of columns, the \emph{subproblem} $(\sigma,\mathcal B)$ has the rows $j\notin\sigma$, the columns $k\in\mathcal B$, odds $s_{jk}$, cell margins $m_{jk}$, row margins $R_j$ for $j\notin\sigma$, $j\le J-1$, and column margins $C_k-\sum_{j\in\sigma}m_{jk}$ for $k\in\mathcal B$; if $J\notin\sigma$, the margin of row $J$ is then $\sum_{k\in\mathcal B}(C_k-\sum_{j\in\sigma}m_{jk})-\sum_{j\notin\sigma,\,j<J}R_j$. The rows in $\sigma$ are \emph{saturated} ($X_{jk}=m_{jk}$ on the columns in $\mathcal B$), and the columns outside $\mathcal B$ are dropped. The margins are \emph{admissible} if no subproblem with $J\in\sigma$ and $\mathcal B\neq\emptyset$ has consistent margins, that is,
\[
\sum_{j\notin\sigma}R_j\neq\sum_{k\in\mathcal B}\Bigl(C_k-\sum_{j\in\sigma}m_{jk}\Bigr)
\]
for every such pair. Both conditions hold outside proper Zariski-closed sets.
\end{definition}

\begin{lemma}\label{lem:forest}
Let the $s_{jk}$ be cycle-generic, let $\theta$ be a point at which all pencils are singular, and let $\mathcal D$ be the set of cells $(j,k)$ with $\beta_k\neq0$ and $\alpha'_j+s_{jk}\beta_k=0$. Then $\mathcal D=\emptyset$.
\end{lemma}

\begin{proof}
If $(j,k)\in\mathcal D$, the equation of $W_k(\theta)x=0$ in row $j$ reads $0=\beta_km_{jk}(\one^\top x)/C_k$, so $\one^\top x=0$. Every other row $i$ then gives $x_i(\alpha'_i/s_{ik}+\beta_k)=0$, so $x$ is supported on the cells of $\mathcal D$ in column $k$ and sums to zero, and column $k$ has at least two cells in $\mathcal D$. The same argument with $V_j$, which forces $y_k=0$ whenever $\beta_k=0$ because $\alpha'_j=-s_{jk'}\beta_{k'}\neq0$ for a cell $(j,k')\in\mathcal D$, shows that every row $j\le J-1$ meeting $\mathcal D$ has at least two cells in $\mathcal D$. A cycle in $\mathcal D$ would give $\prod_is_{j_ik_i}/s_{j_{i+1}k_i}=1$. So $\mathcal D$ is a forest in which every vertex other than row $J$ has degree at least two. A nonempty finite forest has at least two leaves, so $\mathcal D=\emptyset$.
\end{proof}

\begin{lemma}\label{lem:classify}
Let the $s_{jk}$ be cycle-generic, let $\theta\neq0$ be a point at which all pencils are singular, and let $\sigma=\{j:\alpha'_j=0\}$ and $\mathcal B=\{k:\beta_k\neq0\}$. Then $\sigma\neq\{1,\dots,J\}$; if $\mathcal B=\emptyset$, then $\sigma=\{1,\dots,J-1\}$; if $\sigma=\emptyset$, then $\mathcal B=\{1,\dots,K\}$; if $\sigma\cap\{1,\dots,J-1\}\neq\emptyset$, then $\mathcal B\neq\{1,\dots,K\}$; and $\bigl((\alpha'_j)_{j\notin\sigma},(\beta_k)_{k\in\mathcal B}\bigr)$ is a complex solution of the subproblem $(\sigma,\mathcal B)$, in the sense that $\alpha'_j+s_{jk}\beta_k\neq0$ and the entries $X_{jk}=m_{jk}\omega_{jk}/(1+\omega_{jk})$, $j\notin\sigma$, $k\in\mathcal B$, satisfy its column equations and its row equations for $j<J$. Conversely, every such point at which these conditions hold makes all pencils singular.
\end{lemma}

\begin{proof}
If $\mathcal B=\emptyset$, then $V_j(\theta)=-\alpha'_jI_K$ for $j<J$, so $\alpha'_j=0$ for all $j<J$, and $\alpha'_J\neq0$ since $\theta\neq0$. If $\sigma=\emptyset$ and $\beta_k=0$, then $W_k(\theta)=-\sum_j(\alpha'_j/s_{jk})\mathbf e_j\mathbf e_j^\top$ is invertible; so $\sigma=\emptyset$ forces $\mathcal B=\{1,\dots,K\}$. For $j\in\sigma$ with $j<J$, $V_j(\theta)=\diag(\beta_ks_{jk})_kG'_j$, and by the matrix determinant lemma $G'_j$ is singular only if $\sum_km_{jk}=R_j$, which is excluded; so $V_j(\theta)$ is singular only if some $\beta_k=0$, that is, $\mathcal B\neq\{1,\dots,K\}$. Let $k\in\mathcal B$. By Lemma~\ref{lem:forest}, $\alpha'_j+s_{jk}\beta_k\neq0$ for all $j$. The equation of $W_k(\theta)x=0$ in row $j$ reads $x_j=m_{jk}(\one^\top x)/C_k$ for $j\in\sigma$ and $x_j(\alpha'_j/s_{jk}+\beta_k)=\beta_km_{jk}(\one^\top x)/C_k$ for $j\notin\sigma$. A nonzero solution has $\one^\top x\neq0$. If $\sigma$ were all rows, summing would give $\one^\top x=(m_{+k}/C_k)\one^\top x$, impossible since $C_k\neq m_{+k}$; so $\sigma\neq\{1,\dots,J\}$ (if $\mathcal B=\emptyset$ this was shown above). Normalizing $\one^\top x=C_k$ gives $x_j=m_{jk}$ for $j\in\sigma$ and $x_j=X_{jk}$ for $j\notin\sigma$, with $\sum_{j\notin\sigma}X_{jk}=C_k-\sum_{j\in\sigma}m_{jk}$, the column equation of the subproblem. For $j\notin\sigma$, $j<J$, the equation of $V_j(\theta)y=0$ in a coordinate $k\notin\mathcal B$ reads $-\alpha'_jy_k=0$, so $y$ is supported on $\mathcal B$, and the computation of Lemma~\ref{lem:torus} on $\mathcal B$ gives $y_k=X_{jk}$ after normalizing by $\one^\top y=R_j$, which yields the row equation $\sum_{k\in\mathcal B}X_{jk}=R_j$. Conversely, given these conditions, $W_k(\theta)=-\sum_j(\alpha'_j/s_{jk})\mathbf e_j\mathbf e_j^\top$ is singular for $k\notin\mathcal B$ because $\sigma\neq\emptyset$ when $\mathcal B\neq\{1,\dots,K\}$; $V_j(\theta)$ is singular for $j\in\sigma$, $j<J$, because $\mathcal B\neq\{1,\dots,K\}$; and the vectors above, read backward, are kernel vectors of the remaining pencils.
\end{proof}

\begin{lemma}\label{lem:H}
Let the $s_{jk}$ be cycle-generic and the margins admissible. If all pencils are singular at $\theta\neq0$, then $\alpha'_J\neq0$, and if moreover $\alpha'_j\neq0$ for all $j$, then $\theta$ is a complex solution. Consequently $\Delta_{\alpha'_J}$ is invertible.
\end{lemma}

\begin{proof}
If $J\in\sigma$, then $\mathcal B\neq\emptyset$ by Lemma~\ref{lem:classify}, and summing the row equations of the subproblem ($j\notin\sigma$, all $<J$) and its column equations gives $\sum_{j\notin\sigma}R_j=\sum_{k\in\mathcal B}(C_k-\sum_{j\in\sigma}m_{jk})$, which admissibility excludes. If $\sigma=\emptyset$, then $\mathcal B=\{1,\dots,K\}$ and $\theta$ is a complex solution, by Lemma~\ref{lem:classify}. The last statement is the first fact above.
\end{proof}

\begin{lemma}\label{lem:simple}
For generic $T$ and margins, every complex solution is an algebraically simple joint eigenvalue of the $\Gamma_q=\Delta_{\alpha'_J}^{-1}\Delta_q$.
\end{lemma}

\begin{proof}
Let $\zeta$ be a complex solution, normalized by $\alpha'_J=1$. By Lemma~\ref{lem:torus} every pencil has a one-dimensional kernel at $\zeta$, spanned by $x_i$, with left kernel spanned by $y_i$; let $\mathbf B_0=(y_i^\top A_{iq}x_i)_{i,\,q\neq p}$ with $p$ the index of $\alpha'_J$. By the matrix determinant lemma
\begin{gather*}
\det W_k(\theta)=(-1)^J\prod_j\Bigl(\frac{\alpha'_j}{s_{jk}}+\beta_k\Bigr)\Bigl(1-\frac1{C_k}\sum_jX_{jk}(\theta)\Bigr),\\
\det V_j(\theta)=(-1)^K\prod_k(\alpha'_j+s_{jk}\beta_k)\Bigl(1-\frac1{R_j}\sum_kX_{jk}(\theta)\Bigr).
\end{gather*}
If a matrix $W$ has a one-dimensional kernel spanned by $x$ and left kernel spanned by $y$, then $\operatorname{adj}W=c\,xy^\top$ with $c\neq0$, and $\partial_q\det W=\operatorname{tr}(\operatorname{adj}W\,\partial_qW)=c\,y^\top(\partial_qW)x$. Hence $\mathbf B_0$ is an invertible diagonal matrix times the Jacobian of the residuals $1-C_k^{-1}\sum_jX_{jk}$ and $1-R_j^{-1}\sum_kX_{jk}$ ($j<J$) in the chart $\alpha'_J=1$, which is nonsingular by Lemma~\ref{lem:nondeg} and Section~\ref{sec:setting}. Now~\cite[Lemma~3]{Kosir} shows that the joint second root subspace $\bigcap_{q,q'}\ker(\Gamma_q-\zeta_q)(\Gamma_{q'}-\zeta_{q'})$ equals the joint eigenspace, which is one-dimensional. If the joint generalized eigenspace $G$ at $\zeta$ were larger, then for the algebra $\mathfrak A$ of nilpotent operators on $G$ generated by the $\Gamma_q-\zeta_q$ and the largest $r\ge1$ with $\mathfrak A^rG\neq0$, a vector $v\in\mathfrak A^{r-1}G$ with $\mathfrak Av\neq0$ would lie in the joint second root subspace but not in the joint eigenspace.
\end{proof}

\begin{theorem}\label{thm:corner}
Let $T$ and the margins be generic, and let $\Gamma_q=\Delta_{\alpha'_J}^{-1}\Delta_q$. Let $\Gamma_\ast=\Gamma_{\alpha'_1}\cdots\Gamma_{\alpha'_{J-1}}$ and let $U=\operatorname{range}(\Gamma_\ast^{\dim\mathcal H})$, an invariant subspace of all $\Gamma_q$. Then $\dim U=J^{K-1}K^{J-1}$, the joint eigenvalues of the $\Gamma_q|_U$ are exactly the complex solutions, each of multiplicity one, and
\[
E_{11}(x)=\det\Bigl(x\bigl(\Gamma_{\alpha'_1}+s_{11}\Gamma_{\beta_1}\bigr)\big|_U-m_{11}s_{11}\Gamma_{\beta_1}\big|_U\Bigr)=c\prod_{\zeta}\bigl(x-X_{11}(\zeta)\bigr),\qquad c\neq0,
\]
the product over all complex solutions $\zeta$. In particular $\hat P_{111}$, the value at the unique positive solution, is a root of $E_{11}$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:H} the $\Gamma_q$ are defined and commute, so $\mathcal H$ splits into joint generalized eigenspaces, and on the one for $\theta$ the operator $\Gamma_\ast$ has the single eigenvalue $\prod_{j<J}\alpha'_j/\alpha'_J$. Thus $U$ is the sum of the generalized eigenspaces with $\alpha'_j\neq0$ for all $j<J$. By Lemma~\ref{lem:H} these are exactly the complex solutions, and by Lemma~\ref{lem:simple} each is one-dimensional, so $\dim U$ is the number of complex solutions. For generic $T$ this number is the degree of the toric variety of the model~\cite[Cor.~8]{AmendolaEtAl}, which is $J^{K-1}K^{J-1}$~\cite[Cor.~2]{BrysiewiczMaraj}. On the eigenspace of $\theta$ the operator in the determinant acts by $\bigl(x(\alpha'_1+s_{11}\beta_1)-m_{11}s_{11}\beta_1\bigr)/\alpha'_J$, which vanishes exactly at $x=X_{11}$, with nonzero coefficient of $x$.
\end{proof}

\begin{theorem}\label{thm:boundary}
Let $T$ and the margins be generic, and put $f(j,\nu)=j^{\nu-1}\nu^{j-1}$ for $j,\nu\ge1$ and $f(1,0)=1$. A point $\theta$ with $\alpha'_J=1$ is a joint eigenvalue of the $\Gamma_q$ outside $U$, that is, with $\alpha'_j=0$ for some $j\le J-1$, if and only if, with $\sigma=\{j:\alpha'_j=0\}$ and $\mathcal B=\{k:\beta_k\neq0\}$,
\begin{enumerate}
\item $\emptyset\neq\sigma\subseteq\{1,\dots,J-1\}$ and $\mathcal B\neq\{1,\dots,K\}$, with $\mathcal B=\emptyset$ only if $\sigma=\{1,\dots,J-1\}$, and
\item $\bigl((\alpha'_j)_{j\notin\sigma},\,(\beta_k)_{k\in\mathcal B}\bigr)$ is a complex solution of the subproblem $(\sigma,\mathcal B)$.
\end{enumerate}
The subproblem $(\sigma,\mathcal B)$ has exactly $f(J-|\sigma|,|\mathcal B|)$ complex solutions, and each of the corresponding joint eigenvalues is semisimple, of multiplicity $(K-|\mathcal B|)^{|\sigma|}\,|\sigma|^{K-|\mathcal B|}$.
\end{theorem}

For $\mathcal B=\emptyset$ the only complex solution of the subproblem is $\theta=(0,\dots,0,1,0,\dots,0)$.

\begin{proof}
\emph{The set.} By Theorem~\ref{thm:corner}, the joint eigenvalues outside $U$ are the points with $\alpha'_J=1$ at which all pencils are singular and $\alpha'_j=0$ for some $j\le J-1$, so this is Lemma~\ref{lem:classify}.

\emph{The count.} Everything depends on $T$ only through the odds $s_{jk}$. The data of the subproblem, namely $s_{jk}$ and $m_{jk}$ for $j\notin\sigma$ and $k\in\mathcal B$, the $R_j$ for $j\notin\sigma$, $j\le J-1$, and the $C_k-\sum_{j\in\sigma}m_{jk}$ for $k\in\mathcal B$, are, after the invertible change of coordinates $C_k\mapsto C_k-\sum_{j\in\sigma}m_{jk}$, a subset of independent coordinates of the data of the full problem. A proper Zariski-closed set of data of the subproblem therefore pulls back to a proper Zariski-closed set of data of the full problem, and since there are finitely many pairs $(\sigma,\mathcal B)$, for generic $T$ and margins every subproblem has generic data. If $J-|\sigma|\ge2$ and $|\mathcal B|\ge2$, Theorem~\ref{thm:corner} for the subproblem gives exactly $f(J-|\sigma|,|\mathcal B|)$ complex solutions. If $J-|\sigma|=1$, the only row is $J$, with $\alpha'_J=1$, and each column equation $X_{Jk}=C_k-\sum_{j<J}m_{jk}$ determines $\omega_{Jk}$, hence $\beta_k$; if $|\mathcal B|=1$, the row equations determine $\omega_{jk}$ for $j\notin\sigma$, $j\le J-1$, the column equation determines $\omega_{Jk}$, and with $\alpha'_J=1$ these determine $\beta_k$ and then the $\alpha'_j$. Each of these steps requires a target to differ from $0$ and from the corresponding $m_{jk}$, imposing nonzero polynomial conditions on the data. In both cases, and for $\mathcal B=\emptyset$, there is exactly one solution, and $f=1$.

\emph{The multiplicity.} Let $\theta$ satisfy (1) and (2), and put $\mu=|\sigma|$ and $\nu=|\mathcal B|$. For $k\notin\mathcal B$, $W_k(\theta)$ is diagonal with exactly $\mu$ zero entries, so its kernel has dimension $\mu$. For $j\in\sigma$, $\ker V_j(\theta)=G_j'^{-1}\ker\diag(\beta_ks_{jk})_k$ has dimension $K-\nu$. For $k\in\mathcal B$, and for $j\notin\sigma$ with $j\le J-1$, the proof of Lemma~\ref{lem:classify} shows that every kernel vector is determined by $\one^\top x$ and $\one^\top y$, respectively, so these kernels are one-dimensional. By the second fact above, the joint eigenspace at $\theta$ is the tensor product of the kernels, of dimension $(K-\nu)^\mu\mu^{K-\nu}$, and this is at most the algebraic multiplicity $\dim G_\theta$ of $\theta$, where $G_\theta$ is the joint generalized eigenspace. By Theorem~\ref{thm:corner} the eigenvalues in $U$ contribute $f(J,K)$ to $\dim\mathcal H$, so by the count above
\[
J^KK^{J-1}=\dim\mathcal H=f(J,K)+\sum_{\theta\notin U}\dim G_\theta\ \ge\ f(J,K)+\sum_{(\sigma,\mathcal B)}f(J-\mu,\nu)\,(K-\nu)^\mu\mu^{K-\nu},
\]
the sum over the pairs satisfying (1). We show that equality holds, which forces $\dim G_\theta$ to equal the dimension of the joint eigenspace for every $\theta\notin U$; then every $\Gamma_q-\theta_q$ vanishes on $G_\theta$, and $\theta$ is semisimple.

The basis of $\mathcal H=(\C^J)^{\otimes K}\otimes(\C^K)^{\otimes(J-1)}$ is indexed by pairs of maps $g\colon\{1,\dots,K\}\to\{1,\dots,J\}$ and $h\colon\{1,\dots,J-1\}\to\{1,\dots,K\}$. Regard such a pair as a directed graph on the rows and columns, with an edge from each column $k$ to the row $g(k)$ and from each row $j\le J-1$ to the column $h(j)$; row $J$ has no outgoing edge. Let $\mathcal J\ni J$ and $\mathcal B$ be the rows and columns from which row $J$ can be reached, and let $\sigma$ be the remaining rows. The edges out of $\mathcal J\cup\mathcal B$ form a spanning tree of the complete bipartite graph on $\mathcal J\sqcup\mathcal B$, oriented toward $J$, and every spanning tree arises from exactly one such orientation; by Scoins' formula~\cite{Scoins} there are $f(|\mathcal J|,|\mathcal B|)$ of them. The vertices outside $\mathcal J\cup\mathcal B$ cannot have edges into $\mathcal J\cup\mathcal B$, so $g$ maps the columns outside $\mathcal B$ to $\sigma$ and $h$ maps $\sigma$ to the columns outside $\mathcal B$, in $\mu^{K-\nu}(K-\nu)^\mu$ ways, and every such choice occurs. If $\mathcal B=\emptyset$, no row other than $J$ reaches $J$, so $\sigma=\{1,\dots,J-1\}$; if $\mathcal B$ contains every column, then $h$ maps $\sigma$ to the empty set, so $\sigma=\emptyset$; and if $\sigma=\emptyset$, then $g$ maps the columns outside $\mathcal B$ to the empty set, so $\mathcal B$ contains every column. Hence the pairs $(\sigma,\mathcal B)$ that occur are $(\emptyset,\{1,\dots,K\})$, contributing $f(J,K)$, and the pairs satisfying (1), and counting the basis by $(\sigma,\mathcal B)$ gives the equality.
\end{proof}

\subsection*{The maximum likelihood case}

For $T=\one$, all $s_{jk}=1$; the ratios are not cycle-generic, and Theorem~\ref{thm:corner} does not apply. Let $E_{\mathrm{ML}}(x)=\prod_\zeta(x-X_{11}(\zeta))$, the product over the complex solutions for $T=\one$. For generic margins they are nondegenerate, and their number is the maximum likelihood degree (Proposition~\ref{prop:polecount} without poles); for rational margins $E_{\mathrm{ML}}\in\Q[x]$. We obtain $E_{\mathrm{ML}}$ from the eliminants of Theorem~\ref{thm:corner} along a line of seeds through $\one$.

Let the margins and a direction $T'=(t'_{ijk})$ be rational, and for $\eta\in\C$ let $T(\eta)=\one+\eta T'$. For the fixed generic margins, the conditions of Theorem~\ref{thm:corner} fail on a proper Zariski-closed set of seed tables, which contains $\one$, and a line through $\one$ in a generic direction meets it in finitely many points. The construction of Theorem~\ref{thm:corner} is algebraic and does not use positivity of $T$; fixing pivot columns of $\Gamma_\ast^{\dim\mathcal H}$ that are independent for generic $\eta$, the coefficients of the monic polynomial $E_\eta=E_{11}/c$ are rational functions of $\eta$ with rational coefficients, and for $\eta$ outside a finite set $E_\eta(x)=\prod_\zeta(x-X_{11}(\zeta))$, the product over the $J^{K-1}K^{J-1}$ complex solutions for $T(\eta)$, all simple. Multiplying by an element of $\Q(\eta)^\times$, we obtain $E(x,\eta)\in\Q[\eta][x]$ whose coefficients have no common factor $\eta$, and we set $E_0(x)=E(x,0)\neq0$. As $\eta\to0$, some entries of the complex solutions for $T(\eta)$ tend to infinity. In the following definition we use the parameters $\alpha_j=1/\alpha'_j$ and $\beta_k$ of Section~\ref{sec:setting}.

\begin{definition}\label{def:block}
Let $T=\one$. For $(\alpha,\beta)\in(\C^*)^J\times(\C^*)^K$, modulo scaling, let $Z=\{(j,k):1+\alpha_j\beta_k=0\}$ be its set of \emph{poles}. Grouping the rows by the value of $\alpha_j$, $Z$ is the union of the sets of cells $S_1\times Q_1,\dots,S_r\times Q_r$, where $S_i=\{j:\alpha_j=\lambda_i\}$ and $Q_i=\{k:\beta_k=-1/\lambda_i\}$ for distinct $\lambda_1,\dots,\lambda_r$; the $S_i$ are pairwise disjoint, and so are the $Q_i$. Regarding the cell $(j,k)$ as the edge between row $j$ and column $k$ of the complete bipartite graph on rows and columns, as in the definition of cycle-genericity, each $S_i\times Q_i$ is a complete bipartite subgraph, or \emph{biclique}, and these bicliques are vertex-disjoint; we call them the \emph{bicliques} of $(\alpha,\beta)$. Then $(\alpha,\beta)$ is a \emph{solution with poles} if the entries $X_{jk}=m_{jk}\alpha_j\beta_k/(1+\alpha_j\beta_k)$, $(j,k)\notin Z$, satisfy
\[
\sum_kX_{jk}=R_j\quad\Bigl(j\notin\bigcup_iS_i\Bigr),\qquad\sum_jX_{jk}=C_k\quad\Bigl(k\notin\bigcup_iQ_i\Bigr),
\]
and, for $1\le i\le r$,
\begin{equation}\label{eq:balance}
\sum_{j\in S_i}R_j-\sum_{k\in Q_i}C_k=\sum_{j\in S_i,\,k\notin Q_i}X_{jk}-\sum_{j\notin S_i,\,k\in Q_i}X_{jk}.
\end{equation}
Its \emph{weight} is $w=\prod_i\tau(|S_i|,|Q_i|)$, where for integers $a,b\ge1$
\[
\tau(a,b)=\Bigl|\sum_A(-1)^{|A|}\Bigr|,
\]
the sum over the sets $A$ of edges of the complete bipartite graph $K_{a,b}$ that contain no cycle; this is the value $\mathcal T_{K_{a,b}}(0,1)$ of its Tutte polynomial. For instance $\tau(a,b)=0$ if $a=1$ or $b=1$, $\tau(2,b)=b-1$, $\tau(3,3)=20$, $\tau(3,4)=96$, and $\tau(4,4)=1071$.
\end{definition}

The solutions with poles and $Z=\emptyset$ are the complex solutions for $T=\one$, of weight $1$. For a complex solution with any seed and any sets $S$ of rows and $Q$ of columns, subtracting the column equations of $Q$ from the row equations of $S$ gives
\begin{equation}\label{eq:diff}
\sum_{j\in S}R_j-\sum_{k\in Q}C_k=\sum_{j\in S,\,k\notin Q}X_{jk}-\sum_{j\notin S,\,k\in Q}X_{jk},
\end{equation}
which involves no cell of $S\times Q$; \eqref{eq:balance} is its form for $S_i\times Q_i$, in which the poles have canceled. Since $\sum_jR_j=\sum_kC_k$, the sum of the equations~\eqref{eq:balance} follows from the others, so for given bicliques there are as many equations as unknowns $\lambda_i$, $\alpha_j$ ($j\notin\bigcup_iS_i$), and $\beta_k$ ($k\notin\bigcup_iQ_i$), modulo scaling.

\begin{theorem}\label{thm:limit}
Let the margins and the direction $T'$ be rational and generic. As $\eta\to0$, the parameters of the $J^{K-1}K^{J-1}$ complex solutions for $T(\eta)=\one+\eta T'$ converge in $(\C^*)^J\times(\C^*)^K$ modulo scaling, and each solution with poles $\zeta$ is the limit of exactly $w(\zeta)$ of them. Consequently
\[
E_0(x)=c\prod_{\zeta}\bigl(x-X_{11}(\zeta)\bigr)^{w(\zeta)},\qquad c\in\Q^\times,
\]
the product over the solutions with poles with $(1,1)\notin Z$; in particular $E_{\mathrm{ML}}$ divides $E_0$, and $E_0$ does not depend on $T'$.
\end{theorem}

The solutions converging to a $\zeta$ with $(1,1)\in Z$ have $X_{11}\to\infty$, which is why $\deg E_0$ is in general smaller than $J^{K-1}K^{J-1}$. The weight $\tau(|S|,|Q|)$ of a biclique is the number of critical points of a master function on a generic translate of the graphic arrangement of $K_{|S|,|Q|}$, which governs the solutions near it (Lemma~\ref{lem:rate} and what follows it).

We now prove Theorem~\ref{thm:limit}. Write $\omega_{jk}=s_{jk}\alpha_j\beta_k$ with $s_{jk}=t_{1jk}(\eta)/t_{2jk}(\eta)$, so that $\log s_{jk}=\eta d_{jk}+O(\eta^2)$ with $d_{jk}=t'_{1jk}-t'_{2jk}$, and recall
\begin{equation}\label{eq:Xm}
X_{jk}=m_{jk}\frac{\omega_{jk}}{1+\omega_{jk}}=m_{jk}-\frac{m_{jk}}{1+\omega_{jk}}.
\end{equation}
For small $\eta\neq0$ the complex solutions for $T(\eta)$ are given by finitely many Puiseux series in $\eta$; we normalize $\alpha_1=1$ and write $\operatorname{val}$ for the valuation in $\eta$.

\begin{lemma}\label{lem:noescape}
For generic margins, $\operatorname{val}(\alpha_j\beta_k)=0$ for all $j,k$ on every branch. Hence the parameters converge in $(\C^*)^J\times(\C^*)^K$ modulo scaling, every entry $X_{jk}$ converges to a nonzero value or tends to infinity, the latter exactly when $1+\alpha_j\beta_k\to0$, and the limit is a solution with poles.
\end{lemma}

\begin{proof}
Put $d'_{jk}=\operatorname{val}\alpha_j+\operatorname{val}\beta_k=\operatorname{val}\omega_{jk}$. By~\eqref{eq:Xm}, $X_{jk}\to0$ if $d'_{jk}>0$ and $X_{jk}\to m_{jk}$ if $d'_{jk}<0$. For a value $c$ let $S_c=\{j:\operatorname{val}\alpha_j=c\}$ and $Q_c=\{k:\operatorname{val}\beta_k=-c\}$; the cells with $d'_{jk}=0$ form the sets $S_c\times Q_c$. A row in no such set with $Q_c\neq\emptyset$ has, in the limit, the equation $R_j=\sum_{k:d'_{jk}<0}m_{jk}$, and similarly for columns. For a set $S_c\times Q_c$ with $S_c,Q_c\neq\emptyset$, all cells on the right of~\eqref{eq:diff} for $S=S_c$, $Q=Q_c$ have $d'_{jk}\neq0$, so in the limit
\[
\sum_{j\in S_c}R_j-\sum_{k\in Q_c}C_k=\sum_{j\in S_c,\,k\notin Q_c,\,d'_{jk}<0}m_{jk}-\sum_{j\notin S_c,\,k\in Q_c,\,d'_{jk}<0}m_{jk}.
\]
In each of these relations the right side involves only the $m_{jk}$, and the left side is a nonzero linear form in $(R,C)$ modulo $\sum_jR_j-\sum_kC_k$ unless $S_c$ and $Q_c$ are all rows and all columns. There are finitely many such relations, so for generic margins there is a single set $S_c\times Q_c$, which is everything, and $d'_{jk}=0$ for all $j,k$. Then $\alpha_j=(\alpha_j\beta_1)/(\alpha_1\beta_1)$ and $\beta_k=\alpha_1\beta_k$ converge to nonzero limits, and by~\eqref{eq:Xm} the limit of $X_{jk}$ is finite and nonzero unless $1+\alpha_j\beta_k\to0$. In the limit the equations of the rows and columns without poles hold, and so does~\eqref{eq:diff} for each biclique, which involves no poles.
\end{proof}

Let $\zeta$ be the limit of a branch, with poles $Z=\bigcup_iS_i\times Q_i$ and parameters $\lambda_i$. Fix a biclique $S\times Q$ of $\zeta$ with parameter $\lambda$, and write on the branch
\[
\alpha_j=\lambda e^{x_j}\ (j\in S),\qquad\beta_k=-\lambda^{-1}e^{y_k}\ (k\in Q),\qquad \Lambda_{jk}=\log s_{jk}+x_j+y_k,
\]
with $x_j,y_k\to0$; then $1+\omega_{jk}=1-e^{\Lambda_{jk}}$ and $e_{jk}=\operatorname{val}\Lambda_{jk}>0$ on $S\times Q$. The pair $(x,y)$ is determined up to $(x+\phi,y-\phi)$, with $\lambda$ replaced by $\lambda e^{-\phi}$, and $\Lambda_{jk}$ does not depend on this choice. Since the entries off $Z$ stay bounded, \eqref{eq:Xm} and the row and column equations give
\begin{equation}\label{eq:sing}
\sum_{k\in Q}\frac{m_{jk}}{1-e^{\Lambda_{jk}}}=O(1)\quad(j\in S),\qquad\sum_{j\in S}\frac{m_{jk}}{1-e^{\Lambda_{jk}}}=O(1)\quad(k\in Q),
\end{equation}
and $1/(1-e^{\Lambda})=-1/\Lambda+O(1)$.

\begin{lemma}\label{lem:rate}
For generic margins and $T'$, $e_{jk}=1$ for all $(j,k)\in S\times Q$, and $\phi$ can be chosen so that $\operatorname{val}x_j,\operatorname{val}y_k\ge1$. Writing $x=\eta u+o(\eta)$ and $y=\eta v+o(\eta)$, the limit $(u,v)$ satisfies $\ell_{jk}=d_{jk}+u_j+v_k\neq0$ on $S\times Q$ and
\begin{equation}\label{eq:crit}
\sum_{k\in Q}\frac{m_{jk}}{\ell_{jk}}=0\quad(j\in S),\qquad\sum_{j\in S}\frac{m_{jk}}{\ell_{jk}}=0\quad(k\in Q).
\end{equation}
\end{lemma}

\begin{proof}
\emph{$e_{jk}\le1$.} Let $e=\max e_{jk}$ and let $\mathcal K$ be the set of cells with $e_{jk}=e$, a bipartite graph on $S\sqcup Q$. At a vertex of $\mathcal K$ the terms of order $\eta^{-e}$ in~\eqref{eq:sing} come only from its edges in $\mathcal K$, with coefficients $-m_{jk}$ divided by the leading coefficients of $\Lambda_{jk}$, and they cancel; so every vertex of $\mathcal K$ has degree at least two, and $\mathcal K$ contains a cycle. The alternating sum of the $\Lambda_{jk}$ around the cycle equals the alternating sum of the $\log s_{jk}$, which is $\eta\sum\pm d_{jk}+O(\eta^2)$, of valuation exactly $1$ for generic $T'$. Each $\Lambda_{jk}$ on the cycle has valuation $e$, so $e\le1$.

\emph{$\operatorname{val}x,\operatorname{val}y\ge1$.} Let $\kappa$ be the least valuation among the $x_j$ and $y_k$, suppose $\kappa<1$, and let $\xi_j$ and $\upsilon_k$ be their coefficients of $\eta^\kappa$, possibly zero. If $\xi_j=c$ and $\upsilon_k=-c$ for all $j,k$, replace $\phi$ by $\phi+c\eta^\kappa$, which raises $\kappa$; since the valuations lie in $\frac1D\Z$ for a fixed $D$, after finitely many steps either $\kappa\ge1$ or not all $\xi_j+\upsilon_k$ vanish. In the latter case call a cell regular if $\xi_j+\upsilon_k\neq0$; there $\operatorname{val}\Lambda_{jk}=\kappa$, since $\operatorname{val}\log s_{jk}=1>\kappa$, with leading coefficient $\xi_j+\upsilon_k$. The other cells form sets $S'_r\times Q'_r$, with $S'_r=\{j:\xi_j=c_r\}$ and $Q'_r=\{k:\upsilon_k=-c_r\}$ both nonempty. Take, at order $\eta^{-\kappa}$, the equations~\eqref{eq:sing} of the rows and columns in no $S'_r$ or $Q'_r$, and for each $r$ the difference of the equations~\eqref{eq:sing} of the rows in $S'_r$ and of the columns in $Q'_r$, in which the cells of $S'_r\times Q'_r$ cancel. All remaining cells are regular, so each of these equations says that a signed sum of $m_{jk}/(\xi_j+\upsilon_k)$ over regular cells vanishes. Multiply the equation for each row $j$ by $\xi_j$, for each column $k$ by $\upsilon_k$, and for each set $S'_r\times Q'_r$ by $c_r$, and add. If $j\in S'_r$ for a regular cell $(j,k)$, then $k\notin Q'_r$ and $c_r=\xi_j$, and if $k\in Q'_{r'}$, then $j\notin S'_{r'}$ and $-c_{r'}=\upsilon_k$; so every regular cell contributes $m_{jk}\xi_j/(\xi_j+\upsilon_k)$ from its row and $m_{jk}\upsilon_k/(\xi_j+\upsilon_k)$ from its column, and the sum is $\sum_{\text{regular}}m_{jk}$. For generic margins this sum over a nonempty set of cells is nonzero, a contradiction.

\emph{Conclusion.} Now $\Lambda_{jk}=\eta\ell_{jk}+o(\eta)$, so $e_{jk}\ge1$, hence $e_{jk}=1$ and $\ell_{jk}\neq0$, and the terms of order $\eta^{-1}$ in~\eqref{eq:sing} give~\eqref{eq:crit}.
\end{proof}

The equations~\eqref{eq:crit} are the critical point equations of $\Psi=\sum_{S\times Q}m_{jk}\log\ell_{jk}$ as a function of $(u,v)$ modulo $(u,v)\mapsto(u+\phi,v-\phi)$, a space of dimension $|S|+|Q|-1$: the sum of the row equations minus the sum of the column equations vanishes identically. The forms $u_j+v_k$ span the dual of this space, so the hyperplanes $\ell_{jk}=0$ form an essential arrangement, a translate of the graphic arrangement of $K_{|S|,|Q|}$. For generic $d$, a set of them meets exactly when the corresponding edges contain no cycle, in an affine subspace of codimension equal to their number, so by additivity the complement has Euler characteristic $\sum_A(-1)^{|A|}$. The complement is smooth and very affine, so by~\cite[Thm.~1]{Huh} (for arrangement complements, \cite{OrlikTerao,Varchenko}), for generic exponents every critical point of $\Psi$ is nondegenerate, and their number is the absolute value $\tau(|S|,|Q|)$. The set of $(m,d)$ on $S\times Q$ for which this fails is constructible, and its fiber over generic $d$ is not dense, so it is not dense; hence the conclusion holds for generic margins and $T'$.

For disjoint bicliques $S_1\times Q_1,\dots,S_r\times Q_r$, $r\ge0$, merging the rows of each $S_i$ and the columns of each $Q_i$ gives a table of format $a\times b$, where $a=J-\sum_i(|S_i|-1)$ and $b=K-\sum_i(|Q_i|-1)$, with $r$ poles in distinct rows and columns. Let $\stirling nk$ denote the Stirling numbers of the second kind.

\begin{proposition}\label{prop:polecount}
For generic margins and all disjoint bicliques $S_1\times Q_1,\dots,S_r\times Q_r$, the solutions with poles with these bicliques are nondegenerate: the system of Definition~\ref{def:block}, with one of the equations~\eqref{eq:balance} omitted (one of the margin equations if $r=0$), has nonsingular Jacobian with respect to $\lambda_i$, $\alpha_j$ ($j\notin\bigcup S_i$), and $\beta_k$ ($k\notin\bigcup Q_i$), modulo scaling. Their number is
\[
N(a,b;r)=\sum_{s=\max(r,1)}^{a}(-1)^{a-s}(s-1)!\stirling{a-r}{s-r}s^{b-r}.
\]
For $r=0$ this recovers the maximum likelihood degree $\sum_{s=1}^J(-1)^{J-s}(s-1)!\stirling Js s^K$ of the model~\cite[Cor.~32]{BrysiewiczMaraj}.
\end{proposition}

\begin{proof}
Write the unknowns as $\alpha_j$ for $j\notin\bigcup S_i$, $\beta_k$ for $k\notin\bigcup Q_i$, and $\lambda_i$, with $\alpha_j=\lambda_i$ on $S_i$ and $\beta_k=-1/\lambda_i$ on $Q_i$, and let $\mathcal U$ be the set of these unknowns, modulo scaling, at which the $\lambda_i$ are distinct and $1+\alpha_j\beta_k\neq0$ off the bicliques. Then $\mathcal U$ is the complement of hypersurfaces in a torus of dimension $a+b-r-1$, a smooth very affine variety. Let $D_i=\sum_{j\in S_i}R_j-\sum_{k\in Q_i}C_k$, and consider on $\mathcal U$
\[
\mathcal L=\prod_{j\notin\bigcup S_i}\alpha_j^{R_j}\prod_{k\notin\bigcup Q_i}\beta_k^{C_k}\prod_i\lambda_i^{D_i}\prod_{(j,k)\notin Z}(1+\alpha_j\beta_k)^{-m_{jk}}.
\]
Since $\partial\log(1+\alpha_j\beta_k)/\partial\log\alpha_j=\alpha_j\beta_k/(1+\alpha_j\beta_k)$, the derivative of $\log\mathcal L$ with respect to $\log\alpha_j$ is $R_j-\sum_kX_{jk}$, and similarly for $\beta_k$; with respect to $\log\lambda_i$, which enters through the rows in $S_i$ and, with the opposite sign, the columns in $Q_i$, it is $D_i-\sum_{j\in S_i,\,k\notin Q_i}X_{jk}+\sum_{j\notin S_i,\,k\in Q_i}X_{jk}$. So the critical points of $\mathcal L$ are the solutions with poles with these bicliques, and their nondegeneracy is the stated condition on the Jacobian. Factors of $\mathcal L$ that agree up to a monomial and a constant, such as $1+\alpha_j\beta_k=1-\alpha_j/\lambda_i$ for all $k\in Q_i$, or $1-\lambda_i/\lambda_{i'}$ and $1-\lambda_{i'}/\lambda_i$, combine, up to a constant factor, which does not affect the critical points, into one unit with the sum of their exponents. So $\mathcal L$ is a product of powers of torus coordinates and of one unit for each class; the exponents of the units are sums of disjoint sets of the $m_{jk}$, and those of the coordinates are the $R_j$, $C_k$, and $D_i$ shifted by linear combinations of the $m_{jk}$, subject only to the relation coming from $\sum_jR_j=\sum_kC_k$. These exponents are therefore a surjective linear image of the margins, and they are general for generic margins. By~\cite[Thm.~1]{Huh}, all critical points are then nondegenerate, and their number is $(-1)^{a+b-r-1}\chi(\mathcal U)$.

To compute $\chi(\mathcal U)$, project to the $\alpha_j$ and $\lambda_i$. The distinct values among them form an ordered configuration of $s$ distinct points of $\C^*$, consisting of the $r$ values $\lambda_i$ and $s-r$ further values taken by the $\alpha_j$ (no $\alpha_j$ can equal any $\lambda_i$, because $Q_i\neq\emptyset$ and $1+\alpha_j\beta_k=1-\alpha_j/\lambda_i\neq0$ on $\mathcal U$ for $k\in Q_i$), which partition the $a-r$ remaining merged rows into $s-r$ blocks; there are $\stirling{a-r}{s-r}$ such partitions. Modulo scaling, the configuration space of $s\ge1$ distinct points of $\C^*$ is isomorphic to that of $s-1$ distinct points of $\C^*\setminus\{1\}$, of Euler characteristic $(-1)^{s-1}(s-1)!$. Over such a point, each of the $b-r$ remaining $\beta_k$ ranges over $\C^*$ minus the $s$ points $-1/\alpha$, of Euler characteristic $-s$. Over each stratum of configurations the fibers have the same Euler characteristic, so by additivity and multiplicativity, $\chi(\mathcal U)=\sum_s(-1)^{s-1}(s-1)!\stirling{a-r}{s-r}(-s)^{b-r}$, which gives the formula.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:limit}]
By Lemma~\ref{lem:noescape} every branch converges to a solution with poles. Fix one, $\zeta$, and in each biclique $S_i\times Q_i$ fix a row $j_i$ and set $x_{j_i}=0$; this changes $(x,y)$ by a shift of valuation at least $1$, so Lemma~\ref{lem:rate} still applies. As unknowns take $z=(\lambda_i,\ \alpha_j\ (j\notin\bigcup S_i),\ \beta_k\ (k\notin\bigcup Q_i))$ modulo scaling and $(u,v)=(x,y)/\eta$ on the bicliques; as equations, those of the rows and columns without poles, all but one of them if there are no poles, \eqref{eq:diff} for $S_i\times Q_i$ with $i<r$, and $\eta$ times the equations of the rows in $S_i$ and of the columns in $Q_i$ except one column $k_i$, for each $i$. For $\eta\neq0$ these are equivalent to the margin equations: the omitted equations follow from~\eqref{eq:diff} and $\sum_jR_j=\sum_kC_k$. Their number equals the number of unknowns, and they are analytic in $(z,u,v,\eta)$ near $\eta=0$ where all $\ell_{jk}\neq0$, since $\Lambda_{jk}/\eta=(\log s_{jk})/\eta+u_j+v_k$ and cells in $S_i\times Q_{i'}$, $i\neq i'$, have $1+\omega_{jk}\to1-\lambda_i/\lambda_{i'}\neq0$. At $\eta=0$ the first two groups depend only on $z$ and form the system of Proposition~\ref{prop:polecount}, and by~\eqref{eq:Xm} the third group is~\eqref{eq:crit} for each biclique, depending only on $(u,v)$ on that biclique, since the cells outside it are bounded and multiplied by $\eta$. So the Jacobian at $\eta=0$ is block diagonal. The blocks of the first kind are nonsingular by Proposition~\ref{prop:polecount}. At a nondegenerate critical point the Hessian of $\Psi$ in all of $(u,v)$ is symmetric of corank one with kernel spanned by $\mathbf v_0=(\one_S,-\one_Q)$, so its adjugate is a nonzero multiple of $\mathbf v_0\mathbf v_0^\top$, and the minor obtained by deleting the row of $k_i$ and the column of $u_{j_i}$ is nonzero; this is the block of the second kind. By the implicit function theorem, each of the $w(\zeta)$ points $(\zeta,(u,v))$ at $\eta=0$ has a neighborhood containing exactly one solution for each small $\eta$, depending analytically on $\eta$, and these are complex solutions for $T(\eta)$, since $1+\omega_{jk}=1-e^{\Lambda_{jk}}\neq0$ for small $\eta\neq0$. By Lemma~\ref{lem:rate}, for small $\eta$ every complex solution near $\zeta$ lies in one of these neighborhoods. Hence exactly $w(\zeta)$ complex solutions converge to $\zeta$, which proves the first statement. The roots of $E_\eta$ are the values of $X_{11}$ at the complex solutions for $T(\eta)$; they converge to $X_{11}(\zeta)$ if $(1,1)\notin Z$ and tend to infinity otherwise, and the corresponding factors $1-x/X_{11}$ tend to $1$. Since the coefficients of $E(x,\eta)$ have no common factor $\eta$, this gives the formula for $E_0$.
\end{proof}

\begin{corollary}\label{cor:count}
For all $J,K\ge2$,
\[
J^{K-1}K^{J-1}=\sum\tau(|S_1|,|Q_1|)\cdots\tau(|S_r|,|Q_r|)\,N(a,b;r),
\]
the sum over all sets of disjoint bicliques $S_1\times Q_1,\dots,S_r\times Q_r$, with $a\times b$ the format of the merged table. For generic margins, $\deg E_0$ is the same sum over the sets with $(1,1)$ in no biclique.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:limit}, for generic margins and $T'$ every one of the $J^{K-1}K^{J-1}$ complex solutions for $T(\eta)$ converges to a solution with poles $\zeta$, each the limit of $w(\zeta)$ of them; group the $\zeta$ by their bicliques and use Proposition~\ref{prop:polecount}. Whether $(1,1)\in Z$ depends only on the bicliques.
\end{proof}

For $J=2$ every biclique of positive weight is $\{1,2\}\times Q$ with $|Q|\ge2$, of weight $|Q|-1$, and $N(1,b;1)=1$, so the identity reads $K2^{K-1}=(2^K-1)+\sum_{|Q|\ge2}(|Q|-1)$; the second term is the exponent of $\psi-1$ in Corollary~\ref{thm:mle}. For $1\notin Q$ the solution with poles has $X_{11}=m_{11}C_1/\sum_jm_{j1}$, the value of the first stratum under conditional independence, which corresponds to $\psi=1$.

The maximum likelihood eliminant can also be computed at $T=\one$ itself. At a complex solution $\zeta$, the tensor product of the kernel vectors of Lemma~\ref{lem:torus} lies in the kernel of the pencil $L(x)=x(\Delta_{\alpha'_1}+\Delta_{\beta_1})-m_{11}\Delta_{\beta_1}$ at $x=X_{11}(\zeta)$, but $L$ is in general singular. Let $E_{\mathrm{reg}}$ be the monic polynomial whose roots are the finite regular eigenvalues of $L$, with their algebraic multiplicities; it is the greatest common divisor of the determinants of two generic rank-completing perturbations of $L$~\cite[Summary~4.7]{HMP}.

\begin{computation}\label{comp:reg}
In Examples~\ref{ex:233} and~\ref{ex:234}, $E_{\mathrm{reg}}$ was computed in this way, with random perturbations, and $E_{\mathrm{ML}}$ is its factor with a real root at $\hat P_{111}$, of multiplicity one; these statements hold with probability one in the choice of perturbations.
\end{computation}

\begin{conjecture}\label{conj:mle}
With the margins as indeterminates (subject to $\sum_jR_j=\sum_kC_k$), $E_{\mathrm{ML}}$ is irreducible over $\Q(m,C,R)$.
\end{conjecture}

Irreducibility over $\Q$ for particular rational margins can fail on a dense set of margins: if $n$ itself lies in $\mathcal M_{\one}$, then $\hat P=n$, and $E_{\mathrm{ML}}$ has the rational root $n_{111}$.

\section{Fixed points of iterative proportional fitting}\label{sec:ipf}

In this section $n$ and $T$ are positive tables of any format $I\times J\times K$, and complex solutions are as in Section~\ref{sec:setting}. One cycle of iterative proportional fitting is the map $\Phi=\Phi_3\circ\Phi_2\circ\Phi_1$, where
\[
\Phi_1(P)_{ijk}=P_{ijk}\frac{n_{ij+}}{P_{ij+}},\qquad\Phi_2(P)_{ijk}=P_{ijk}\frac{n_{i+k}}{P_{i+k}},\qquad\Phi_3(P)_{ijk}=P_{ijk}\frac{n_{+jk}}{P_{+jk}},
\]
defined for complex tables whose margins are nonzero. Each $\Phi_m$ multiplies $P$ by a function of two of the three indices, so $\Phi$ preserves the set of complex tables $T\circ(a_{ij}b_{ik}c_{jk})$, and a table with the margins of $n$ is fixed by $\Phi$. In particular, every complex solution is a fixed point of $\Phi$.

Let $S$ be a complex solution and write tables near $S$ as $S\circ\exp(z)$. The tangent space at $S$ of the set above is $\mathcal V=\mathcal L_1+\mathcal L_2+\mathcal L_3$, where $\mathcal L_1$, $\mathcal L_2$, and $\mathcal L_3$ consist of the tables $z$ that depend only on $(i,j)$, on $(i,k)$, and on $(j,k)$, respectively. Let $\Pi_1$ be the operator of weighted averaging over the fibers of the first margin,
\[
(\Pi_1z)_{ijk}=\frac1{S_{ij+}}\sum_{l}S_{ijl}z_{ijl},
\]
which is defined because $S_{ij+}=n_{ij+}\neq0$, and define $\Pi_2$ and $\Pi_3$ in the same way. Each $\Pi_m$ is idempotent with image $\mathcal L_m$. Since $S$ has the margins of $n$, the derivative of $\log\Phi_m$ at $S$ in the coordinates $z$ is $I-\Pi_m$, and the derivative of $\Phi$ at $S$ is
\[
D_S=(I-\Pi_3)(I-\Pi_2)(I-\Pi_1),
\]
which maps $\mathcal V$ into itself. We call $S$ \emph{linearly attracting} if the spectral radius of $D_S$ on $\mathcal V$ is less than one, and \emph{linearly unstable} if it is greater than one; in the first case iterative proportional fitting converges to $S$ geometrically from every starting table $T\circ(a_{ij}b_{ik}c_{jk})$ sufficiently close to $S$.

Geometric convergence of iterative proportional fitting was proved by Fienberg~\cite{Fienberg} for two-way tables, by showing that one cycle is a contraction, and for the scaling of a matrix to a doubly stochastic matrix $P$ the asymptotic rate is $\sigma_2(P)^2$, the square of its second largest singular value~\cite{Knight}. The derivative $D_S$ above is the corresponding object at every complex solution of the three-margin problem. At solutions other than $\hat P$ the weights $S_{ijk}$ are not all positive. For a solution with real entries the quadratic form
\[
H_S(z)=\sum_{ijk}S_{ijk}z_{ijk}^2\qquad(z\in\mathcal V\text{ real})
\]
decides whether $S$ attracts. With the design matrix $\mathbf A$ of Section~\ref{sec:setting}, $\mathcal V$ is the row space of $\mathbf A$, and for $z=\mathbf A^\top\vartheta$, $H_S(z)=\vartheta^\top\mathbf A\diag(S)\mathbf A^\top\vartheta$. So $S$ is nondegenerate exactly when $H_S$ is nondegenerate on $\mathcal V$, which by Lemma~\ref{lem:nondeg} holds at every complex solution for fixed $T$ and generic margins.

\begin{theorem}\label{thm:realfix}
Let $S$ be a complex solution with real entries. If $H_S$ is positive definite on $\mathcal V$, then $S$ is linearly attracting. If $H_S$ is nondegenerate on $\mathcal V$ and not positive definite, then $S$ is linearly unstable. If $H_S(z)<0$ for some real $z\in\mathcal V$, then $S$ is not linearly attracting. In particular, for generic margins a solution with real entries is linearly attracting if $H_S$ is positive definite on $\mathcal V$, and linearly unstable otherwise.
\end{theorem}

\begin{proof}
On $\mathcal L_1$ the form is $H_S(w)=\sum_{ij}S_{ij+}w_{ij}^2=\sum_{ij}n_{ij+}w_{ij}^2$, which is positive definite, and the same holds on $\mathcal L_2$ and $\mathcal L_3$. Let $h(z)=\sum_{ijk}S_{ijk}|z_{ijk}|^2$ be the Hermitian extension of $H_S$. For $w\in\mathcal L_1$,
\[
\sum_{ijk}S_{ijk}\bigl(z_{ijk}-(\Pi_1z)_{ij}\bigr)\bar w_{ij}=\sum_{ij}\bar w_{ij}\Bigl(\sum_kS_{ijk}z_{ijk}-S_{ij+}(\Pi_1z)_{ij}\Bigr)=0,
\]
so $\Pi_1$ is the $h$-orthogonal projection onto $\mathcal L_1$, and similarly for $\Pi_2$ and $\Pi_3$. Hence $h(z)=h((I-\Pi_m)z)+h(\Pi_mz)\ge h((I-\Pi_m)z)$, with equality only if $\Pi_mz=0$, and so $h(D_Sz)\le h(z)$ for all $z\in\mathcal V$. If $H_S$ is positive definite, then $h$ is an inner product on $\mathcal V$, and $h(D_Sz)=h(z)$ forces $\Pi_1z=\Pi_2z=\Pi_3z=0$, that is, $z$ is $h$-orthogonal to $\mathcal L_1$, $\mathcal L_2$, and $\mathcal L_3$, hence to $\mathcal V$, so $z=0$ for $z\in\mathcal V$; since the unit sphere of $\mathcal V$ is compact, the operator norm of $D_S$ on $\mathcal V$ for $h$ is less than one, and so is its spectral radius. Suppose that $H_S$ is nondegenerate on $\mathcal V$ and not positive definite. If $D_Sz=\lambda z$ with $|\lambda|=1$ and $z\neq0$, then $h(D_Sz)=h(z)$ forces $\Pi_1z=0$, then $\Pi_2z=0$, then $\Pi_3z=0$, so $\lambda=1$ and $z$ is $h$-orthogonal to $\mathcal L_1$, $\mathcal L_2$, and $\mathcal L_3$, hence to $\mathcal V$, contradicting nondegeneracy. So $D_S$ has no eigenvalue of modulus one on $\mathcal V$. In general, if the spectral radius of $D_S$ on $\mathcal V$ were less than one, then $D_S^kz\to0$ and $H_S(z)=h(z)\ge h(D_S^kz)\to0$ for every real $z\in\mathcal V$, so $H_S$ would be positive semidefinite. This proves the third statement, and in the nondegenerate case it shows that the spectral radius is greater than one. The last statement follows, since for generic margins $H_S$ is nondegenerate.
\end{proof}

\begin{corollary}\label{prop:attract}
The fitted table $\hat P$ is linearly attracting.
\end{corollary}

\begin{proof}
Since $\hat P$ is positive, $H_{\hat P}$ is positive definite.
\end{proof}

\begin{theorem}\label{thm:22Kreal}
Let $I=2$, and let $S$ be a table with nonzero real entries and positive cell totals $S_{+jk}$ whose odds have the form $S_{1jk}/S_{2jk}=s_{jk}\alpha_j\beta_k$ with real $\alpha_j,\beta_k$. If $S$ is not positive, then $H_S(z)<0$ for some real $z\in\mathcal V$. Consequently $\hat P$ is the only complex solution with real entries that is linearly attracting, and for generic margins every other complex solution with real entries is linearly unstable.
\end{theorem}

\begin{proof}
Write $m_{jk}=S_{+jk}>0$ and $\omega_{jk}=S_{1jk}/S_{2jk}=s_{jk}\alpha_j\beta_k$, and let $u_j$ and $v_k$ be the signs of $\alpha_j$ and $\beta_k$. If all $\omega_{jk}>0$, then $S_{1jk}=m_{jk}\omega_{jk}/(1+\omega_{jk})$ and $S_{2jk}=m_{jk}/(1+\omega_{jk})$ are positive; so some $\omega_{jk}<0$. Every $z\in\mathcal V$ has the form $z_{ijk}=a'_{ij}+b'_{ik}+c'_{jk}$. For fixed $a',b'$, the terms of $H_S(z)$ corresponding to the cell $(j,k)$ are $S_{1jk}(A_1+c'_{jk})^2+S_{2jk}(A_2+c'_{jk})^2$ with $A_i=a'_{ij}+b'_{ik}$, and since $S_{1jk}+S_{2jk}=m_{jk}>0$ their minimum over $c'_{jk}$ is $p_{jk}(\delta_j+\varepsilon_k)^2$, where
\[
p_{jk}=\frac{S_{1jk}S_{2jk}}{m_{jk}},\qquad\delta_j=a'_{1j}-a'_{2j},\qquad\varepsilon_k=b'_{1k}-b'_{2k}.
\]
The $\delta_j$ and $\varepsilon_k$ are arbitrary, so it suffices to find them with $\sum_{jk}p_{jk}(\delta_j+\varepsilon_k)^2<0$. The sign of $p_{jk}$ is that of $\omega_{jk}$, namely $u_jv_k$, and it is negative for some cell. Put $\delta_j=u_j$ and $\varepsilon_k=-v_k$. Then $\delta_j+\varepsilon_k=0$ where $u_jv_k=1$ and $\delta_j+\varepsilon_k=\pm2$ where $u_jv_k=-1$, so the sum is $4\sum_{u_jv_k=-1}p_{jk}<0$.

A complex solution with real entries has positive cell totals $n_{+jk}$ and real odds $s_{jk}\alpha_j\beta_k$; rescaling so that $\beta_1$ is real makes all $\alpha_j$ and then all $\beta_k$ real. If it is positive, it equals $\hat P$. So the theorem applies to every complex solution $S\neq\hat P$ with real entries, and by Theorem~\ref{thm:realfix} $S$ is not linearly attracting, and is linearly unstable when $H_S$ is nondegenerate, which holds for generic margins by Lemma~\ref{lem:nondeg}. By Corollary~\ref{prop:attract}, $\hat P$ is linearly attracting.
\end{proof}

Complex solutions other than $\hat P$ can be linearly attracting (Example~\ref{ex:attract}), so Theorem~\ref{thm:22Kreal} does not extend to them.

\begin{conjecture}\label{conj:attract}
Let $S=T\circ(a_{ij}b_{ik}c_{jk})$ be a table of any format with complex factors, nonzero real entries, and positive two-way margins. If $S$ is not positive, then $H_S(z)<0$ for some real $z\in\mathcal V$. In particular, $\hat P$ is the only complex solution with real entries that is linearly attracting.
\end{conjecture}

\begin{computation}\label{comp:attract}
For random $3\times3\times3$ tables, with random seeds and with $T=\one$, all complex solutions were computed by homotopy continuation; at none of those with real entries other than $\hat P$ is $H_S$ positive definite on $\mathcal V$. The same holds for random tables of formats $3\times3\times3$ and $3\times3\times4$ in the model with real factors, positive two-way margins, and a negative entry, and maximizing the least eigenvalue of $H_S$ on $\mathcal V$ over such tables of formats up to $3\times4\times4$ gives only negative values, which tend to $0$ as the negative entries tend to $0$.
\end{computation}

\appendix

\section{Examples}\label{sec:examples}

\begin{example}\label{ex:generic}
Let $K=3$ and
\[
(t_{ij1})=\begin{pmatrix}2&1\\1&5\end{pmatrix},\quad(t_{ij2})=\begin{pmatrix}1&4\\3&1\end{pmatrix},\quad(t_{ij3})=\begin{pmatrix}3&1\\2&2\end{pmatrix},
\]
\[
(n_{ij1})=\begin{pmatrix}12&5\\8&10\end{pmatrix},\quad(n_{ij2})=\begin{pmatrix}7&14\\11&6\end{pmatrix},\quad(n_{ij3})=\begin{pmatrix}9&6\\4&13\end{pmatrix}.
\]
The polynomial $E$ of Theorem~\ref{thm:main} has degree $12$ and is irreducible over $\Q$. Its real roots are $0.1734984020$, $0.1779707973$, $0.9717681410$, $1.2197185992$, $1.9477252408$, and $2.8146073184$, and the root given by Proposition~\ref{prop:select} is $\hat\psi=1.2197185992$.
\end{example}

\begin{example}\label{ex:mle}
With the counts of Example~\ref{ex:generic} and $T=\one$, $E(\psi)$ is a constant multiple of $(\psi-1)^5F(\psi)$, where
\begin{multline*}
F(\psi)=4236232000\,\psi^7+17421462240\,\psi^6+27735604391\,\psi^5+5810133454\,\psi^4\\
-45268267044\,\psi^3-75784685929\,\psi^2-54554310492\,\psi-16963914240,
\end{multline*}
is irreducible over $\Q$ and has the single real root $\hat\psi=1.4210239993$, the maximum likelihood estimate of the common odds ratio.
\end{example}

\begin{example}\label{ex:coincide}
With the counts of Example~\ref{ex:generic}, replace the seed of the second stratum by $(t_{ij2})=\bigl(\begin{smallmatrix}5&1\\1&2\end{smallmatrix}\bigr)$, so that $\rho_1=\rho_2=10$ and $\rho_3=3$. By Theorem~\ref{thm:main}(4), $E$ has a zero of order $e(2)=2$ at $\psi=1/10$ and none at $\psi=1/3$. The polynomial $F=E/(\psi-1/10)^2$ has degree $10$ and is irreducible over $\Q$, so there are exactly $10$ complex solutions. Its real roots are $0.1866899379$, $0.1914227063$, $0.2048183050$, and $0.2301448908$, and $\hat\psi=0.2048183050$.
\end{example}

\begin{example}\label{ex:233generic}
Let $J=K=3$, with rows indexed by $j$ and columns by $k$,
\[
(t_{1jk})=\begin{pmatrix}3&3&4\\5&1&1\\5&5&2\end{pmatrix},\quad(t_{2jk})=\begin{pmatrix}2&5&3\\2&5&2\\3&4&3\end{pmatrix},\quad
(n_{1jk})=\begin{pmatrix}1&1&8\\7&8&5\\8&3&5\end{pmatrix},\quad(n_{2jk})=\begin{pmatrix}8&2&3\\2&5&9\\2&4&4\end{pmatrix}.
\]
The polynomial $E_{11}$ of Theorem~\ref{thm:corner} has degree $81$ and is irreducible over $\Q$. It has $33$ real roots, of which five lie in the interval $(0,m_{11})=(0,9)$: $2.2887616252$, $2.7354972215$, $3.2838372433$, $4.2591282778$, and $4.5510375640$. The entry of the fitted table is $\hat P_{111}=3.2838372433$.
\end{example}

\begin{example}\label{ex:232boundary}
Keep the first two columns $k=1,2$ of the tables of Example~\ref{ex:233generic}, so that $J=3$ and $K=2$, with $m_{\cdot1}=(9,9,10)$, $m_{\cdot2}=(3,13,7)$, $R=(2,15,11)$, and $C=(16,12)$. Then $\dim\mathcal H=36$. The joint eigenvalues of the $\Gamma_q$ in $U$ are the $12$ complex solutions. Normalized by $\alpha'_3=1$, the joint eigenvalues outside $U$ described by Theorem~\ref{thm:boundary} are the following, where the third column lists the entries $X_{jk}$, $j=1,2,3$, in the column $k\in\mathcal B$:
\begin{center}
\begin{tabular}{ccccc}
\toprule
$\sigma$ & $\mathcal B$ & $(X_{1k},X_{2k},X_{3k})$ & $(\alpha'_1,\alpha'_2,\beta_1,\beta_2)$ & multiplicity\\
\midrule
$\{1\}$ & $\{1\}$ & $(9,15,-8)$ & $(0,\tfrac4{15},-\tfrac4{15},0)$ & $1$\\
$\{2\}$ & $\{1\}$ & $(2,9,5)$ & $(\tfrac{63}{20},0,\tfrac35,0)$ & $1$\\
$\{1\}$ & $\{2\}$ & $(3,15,-6)$ & $(0,\tfrac{16}{1625},0,-\tfrac{24}{65})$ & $1$\\
$\{2\}$ & $\{2\}$ & $(2,13,-3)$ & $(-\tfrac9{125},0,0,-\tfrac6{25})$ & $1$\\
$\{1,2\}$ & $\{1\}$ & $(9,9,-2)$ & $(0,0,-\tfrac1{10},0)$ & $2$\\
$\{1,2\}$ & $\{2\}$ & $(3,13,-4)$ & $(0,0,0,-\tfrac{16}{55})$ & $2$\\
$\{1,2\}$ & $\emptyset$ & & $(0,0,0,0)$ & $16$\\
\bottomrule
\end{tabular}
\end{center}
For instance, for $\sigma=\{1\}$ and $\mathcal B=\{1\}$, the first row is saturated ($X_{11}=m_{11}=9$), the second row meets its margin in the single remaining column ($X_{21}=R_2=15$), and $X_{31}=C_1-X_{11}-X_{21}=-8$. Each of these eigenvalues is semisimple, and $12+4\cdot1+2\cdot2+16=36$.
\end{example}

\begin{example}\label{ex:233}
With the counts of Example~\ref{ex:233generic} and $T=\one$, the polynomial $E_{\mathrm{ML}}$ has degree $31$, is irreducible over $\Q$, and has the single real root $\hat P_{111}=4.1615312803$. There are twelve solutions with poles of positive weight satisfying $Z\neq\emptyset$ and $(1,1)\notin Z$, each with a single biclique $Z=S\times Q$, for seven choices of $(S,Q)$, and
\begin{multline*}
E_0(x)=c\,E_{\mathrm{ML}}(x)\,(11x^2-104x+288)(1045x^2-10233x+29808)(92x^2-663x+2025)\\
\cdot(430x^2-3393x+7290)(21x^2-191x+720)(23x-90)^2(7x-36)^2,
\end{multline*}
of degree $45$. In this order, the factors after $E_{\mathrm{ML}}$ belong to the bicliques $S\times Q$ with $(S,Q)$ equal to $(\{1,2\},\allowbreak\{2,3\})$, $(\{1,3\},\allowbreak\{2,3\})$, $(\{2,3\},\allowbreak\{1,2\})$, $(\{2,3\},\allowbreak\{1,3\})$, $(\{2,3\},\allowbreak\{2,3\})$, $(\{2,3\},\allowbreak\{1,2,3\})$, and $(\{1,2,3\},\allowbreak\{2,3\})$. The other $36$ of the $81$ complex solutions for $T(\eta)$ have $X_{11}\to\infty$; $20$ of them converge to the solution with poles $Z=\{1,2,3\}\times\{1,2,3\}$.
\end{example}

\begin{example}\label{ex:234}
Let $J=3$, $K=4$, $T=\one$, and
\[
(n_{1jk})=\begin{pmatrix}8&3&5&8\\2&3&2&5\\9&2&4&4\end{pmatrix},\qquad(n_{2jk})=\begin{pmatrix}9&2&5&3\\1&7&1&3\\5&5&2&9\end{pmatrix}.
\]
The polynomial $E_{\mathrm{ML}}$ has degree $115$, is irreducible over $\Q$, and has the single real root $\hat P_{111}=9.9706390967$. By Corollary~\ref{cor:count}, $E_0$ has degree $216$.
\end{example}

\begin{example}\label{ex:attract}
Let $K=3$ and
\[
(t_{ij1})=\begin{pmatrix}197&53\\98&102\end{pmatrix},\quad(t_{ij2})=\begin{pmatrix}23&5\\23&57\end{pmatrix},\quad(t_{ij3})=\begin{pmatrix}142&79\\85&48\end{pmatrix},
\]
\[
(n_{ij1})=\begin{pmatrix}132&430\\663&34\end{pmatrix},\quad(n_{ij2})=\begin{pmatrix}77&439\\472&34\end{pmatrix},\quad(n_{ij3})=\begin{pmatrix}107&518\\785&3493\end{pmatrix}.
\]
The polynomial $E$ has degree $12$, and $\hat\psi=0.0103229485$. At the pair of complex conjugate solutions with $\psi=-0.0429312847\pm0.0067384684i$, the spectral radius of $D_S$ on $\mathcal V$ is $0.5347$, so these solutions are linearly attracting; at the fitted table it is $0.7310$.
\end{example}

\begin{example}\label{ex:threereal}
Let $K=2$, $T=\one$, and
\[
(n_{ij1})=\begin{pmatrix}10&1\\3&1\end{pmatrix},\qquad(n_{ij2})=\begin{pmatrix}1&1\\50&10\end{pmatrix}.
\]
Then $N=11\neq\sum_kr_kc_k/N_k$, and $E(\psi)$ is a constant multiple of $(\psi-1)F(\psi)$ with
\[
F(\psi)=10812\,\psi^3+3686\,\psi^2-5687\,\psi-2420,
\]
irreducible over $\Q$, with the three real roots $-0.5882641171$, $-0.5054368472$, and $0.7527834652$. Each is the common odds ratio of a complex solution with real entries, and $\hat\psi=0.7527834652$.
\end{example}

\section*{Acknowledgments}

The author expresses gratitude for the contributions of Claude Opus 5.5.

\end{document}